\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor,booktabs,tikz}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B5552B}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Electric fields of the six-vertex model at Delta = -1/2},
 pdfauthor={Yan Ru Pei},
 pdfkeywords={six-vertex model, percolation, Gaussian free field, Coulomb gas, electric field, pivotal}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Ez}{\mathbf E_0}
\newcommand{\Pz}{\mathbf P_0}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\cw}{\mathsf c}
\newcommand{\BB}{\mathcal B}
\newcommand{\Nst}{\mathsf N}
\newcommand{\Rs}{\mathsf R}
\newcommand{\Ss}{\mathsf S}

\newcommand{\Int}{\operatorname{int}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\inputstatus}{The manuscripts \cite{OA-GFF,OA-FK} and \cite{Pei} are unrefereed preprints.
We checked the proofs of the statements that we use with AI assistance, and no human has refereed those checks. For \cite{OA-FK} the check took the published results used there for granted. It found several points that need repairs, none of which in our view affects Theorems~\ref{thm:SLE} and~\ref{thm:onearm}. The main ones are the proof of Lemma~14.1 there, where the printed references form a circle which an estimate in the same proof removes, and some steps in Section~9 which are not written out.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OA-FK} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OA-FK} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OA-FK}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a marked boundary point (called \(p\) there). After taking differences only finitely many positions remain, all far from this point, and the path from it to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed. Theorems~\ref{thm:SLE} and~\ref{thm:onearm} depend on it, and so do Proposition~\ref{prop:variance} and Theorem~\ref{thm:B}. Our check does not replace peer review.}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\title{\bfseries Electric fields of the six-vertex model at \(\Delta=-\tfrac12\)}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25577442}{doi:10.5281/zenodo.25577442}}
\begin{document}
\maketitle
\begin{abstract}
\noindent At each vertex of the six-vertex model with weights \(a=b=1\), \(c=\sqrt3\) we define two complex conjugate functions \(U_+\) and \(U_-\) of the four arrows. We prove that their correlations at separated vertices converge, after one multiplicative normalization \(n(R)=R^{-3/4+o(1)}\) per vertex, to the neutral Coulomb gas product \(\prod_{i<l}|z_i-z_l|^{\frac32s_is_l}\). The averages of \(U_\pm\) converge, jointly with the height function, to the renormalized exponentials \(\ee^{\pm\ii\pi H}\) of its Gaussian limit \(H\). We also prove an exact formula for the pair correlation on the lattice. The model is coupled to critical bond percolation, and \(\mathbf E[U_+(v)U_-(w)]\) is \(\frac32\) times the probability that \(v\) is pivotal for the position of the loop at \(w\), plus \(\frac12\) times the probability that \(v\) is pivotal for a connection between the ends of \(w\). Three inputs come from recent preprints that have not been refereed: the existence of a Gaussian limit of the height function in the plane, the convergence of one chordal percolation interface to \(\mathrm{SLE}_6\), and the one-arm exponent. We derive the variance of the Gaussian limit from the last two. These two come from the same preprint of OpenAI, and a public audit disputes its proof.
\end{abstract}

\section{Introduction}
\label{sec:intro}

\subsection{The question}

The six-vertex model puts an arrow on every edge of \(\Z^2\) so that two arrows enter and two leave each vertex. We take the weights \(a=b=1\) and \(c=\sqrt3\), so \(\Delta=(a^2+b^2-c^2)/(2ab)=-\frac12\). The arrows are the gradient of an integer height function \(h\) on the faces: the face on the left of an arrow is one higher than the face on its right. At large scales \(h\) converges to a Gaussian free field \(H\). In the Coulomb gas description of the model, the scaling limits of local observables are built from derivatives of \(H\) and from exponentials \(\ee^{\ii\alpha H}\), the electric operators. An exponential of a smooth average of \(h\) is easy to control when \(h\) has a Gaussian limit. A function of the arrows at a single vertex is not, because its limit depends on the model at the lattice scale.

We treat a case in which the limits of all correlations can be identified. We find a function of the four arrows at one vertex whose scaling limit is exactly the renormalized exponential \(\ee^{\ii\pi H}\), and we prove convergence of all its correlations at separated points. At \(\Delta=-\frac12\) the model is coupled to critical bond percolation on the square lattice. Tiles of the percolation configuration are independent, and this independence drives the proof.

\subsection{Results}

Colour the faces of \(\Z^2\) like a chessboard, and call them \emph{primal} and \emph{dual}. Normalize \(h\) to be even on primal faces. This leaves an additive constant in \(2\Z\) undetermined. The \emph{plane law} \(\Pz\) is the limit of the balanced tori of Section~\ref{sec:identity}: the torus \((\Z/M\Z)\times(\Z/L\Z)\) with as many left as right arrows in each column of horizontal edges, \(M\to\infty\) first and then \(L\to\infty\), both along even numbers. Expectation is \(\Ez\).

At a vertex \(v\) let \(p,q\) be the two primal faces and \(d,f\) the two dual faces. The vertex is an \emph{alternator} if \(h(p)=h(q)\) and \(h(d)=h(f)\). These are the vertices of weight \(c\). Put
\[
 \Ss_v=\tfrac14\bigl(h(d)-h(p)+h(d)-h(q)+h(f)-h(p)+h(f)-h(q)\bigr).
\]
At an alternator \(\Ss_v=\pm1\), and at every other vertex \(\Ss_v=0\). Let \(\Rs_v=0\) at an alternator. At the other vertices exactly one of the two pairs of opposite faces has equal heights. Let \(\Rs_v=1\) if \(h(p)=h(q)\) and \(\Rs_v=-1\) if \(h(d)=h(f)\). The \emph{electric fields} are
\[
 U_\pm(v)=\Rs_v\pm\ii\eta\,\Ss_v,\qquad \eta=\tan\frac\pi6=\frac1{\sqrt3}.
\]
They depend on the four arrows at \(v\) only, and \(U_-=\overline{U_+}\).

The first result expresses the pair correlation in terms of percolation. The primal faces are the vertices of a square lattice, rotated by \(45^\circ\), whose bonds join the two primal faces at a vertex of \(\Z^2\). So the vertices \(v\in\Z^2\) are in bijection with the bonds, and we identify them. Let every bond be open with probability \(\frac12\), independently. Between open clusters and dual clusters run loops (Section~\ref{sec:defs}). For a bond \(w\) let \(J_w\) be the event that the ends of \(w\) are joined by open bonds other than \(w\). For exactly one of the two states of \(w\) a single loop passes \(w\) twice. Let \(k_w=+1\) if the dual faces at \(w\) are inside this loop, and \(k_w=-1\) if the primal ones are. Both \(k_w\) and \(\one_{J_w}\) are functions of the bonds other than \(w\). A bond \(v\) is \emph{pivotal} for a function if changing the state of \(v\) changes its value.

\begin{mainthm}[Exact pair formula]
\label{thm:A}
The functions \(k_w\) and \(\one_{J_w}\) are nondecreasing in the bonds other than \(w\). For \(v\ne w\),
\begin{align*}
 \Ez[U_+(v)U_-(w)]&=\tfrac32\,\PP(v\text{ is pivotal for }k_w)+\tfrac12\,\PP(v\text{ is pivotal for }J_w),\\
 \Ez[U_+(v)U_+(w)]&=0 .
\end{align*}
\end{mainthm}

In particular the pair correlation is real and nonnegative. It is positive by Lemma~\ref{lem:pairsize}. For \(R\ge1\) let
\[
 n(R)=\Ez[U_+(0)U_-(w_R)]^{1/2}>0,\qquad w_R=(\lfloor R\rfloor,0).
\]

Let \(K(z,z')=-\frac3{2\pi^2}\log|z-z'|\). For a smooth compactly supported function \(g\) on \(\R^2\) write \(K(g,g')=\iint K(z,z')g(z)g'(z')\,\dd z\,\dd z'\) and \(h_R(g)=\int h(Rz)g(z)\,\dd z\), where \(h(x)\) is the height of the face that contains \(x\). If \(\int g\in\pi\Z\) then \(\ee^{\ii h_R(g)}\) does not depend on the even constant in \(h\). The \emph{compact Gaussian field} \(H\) is determined by
\begin{equation}
 \label{eq:compact}
 \mathbf E\,\ee^{\ii H(g)}=\one_{\{\int g=0\}}\,\ee^{-\frac12K(g,g)}\qquad\Bigl(\int g\in\pi\Z\Bigr).
\end{equation}
It is a Gaussian free field together with an independent uniform constant modulo \(2\). The renormalized exponentials are defined as follows. Let \(\rho\) be a compactly supported probability density, bounded and with finite energy, and let \(\rho_z^t\) be its image under \(x\mapsto z+tx\). For smooth compactly supported \(f\) and \(s=\pm1\) put
\begin{equation}
 \label{eq:Vdef}
 V_s(f)=\lim_{t\downarrow0}C_\rho^{-1}t^{-3/4}\int f(z)\,\ee^{\ii s\pi H(\rho_z^t)}\,\dd z,\qquad
 C_\rho=\exp\Bigl(\tfrac34\iint\log|x-y|\,\rho(x)\rho(y)\,\dd x\,\dd y\Bigr).
\end{equation}
The limit exists in \(L^2\) and does not depend on \(\rho\), and \(\mathbf E[V_s(f)\overline{V_s(g)}]=\iint f(z)\overline{g(z')}\,|z-z'|^{-3/2}\,\dd z\,\dd z'\) (Section~\ref{sec:products}).

\begin{mainthm}[Scaling limit]
\label{thm:B}
\begin{enumerate}
\item[(i)] \(n(R)=R^{-3/4+o(1)}\) as \(R\to\infty\).
\item[(ii)] Let \(z_1,\dots,z_k\in\R^2\) be distinct, \(s_1,\dots,s_k\in\{\pm1\}\), and let \(v_i\) be vertices with \(v_i=Rz_i+o(R)\). Then
\[
 n(R)^{-k}\,\Ez\prod_{i=1}^kU_{s_i}(v_i)\longrightarrow\one_{\{\sum_is_i=0\}}\prod_{i<l}|z_i-z_l|^{\frac32s_is_l}\qquad(R\to\infty).
\]
\item[(iii)] Let \(\lfloor x\rceil\) be the vertex nearest to \(x\). For smooth compactly supported \(f_1,\dots,f_k\), signs \(s_i\), and real smooth compactly supported \(g_1,\dots,g_m\) with \(\int g_j=0\), the vector
\[
 \Bigl(n(R)^{-1}\!\int f_i(z)\,U_{s_i}(\lfloor Rz\rceil)\,\dd z\Bigr)_{i\le k},\qquad\bigl(h_R(g_j)\bigr)_{j\le m}
\]
converges in law, with all moments, to \(\bigl(V_{s_i}(f_i)\bigr)_{i\le k},\bigl(H(g_j)\bigr)_{j\le m}\).
\end{enumerate}
\end{mainthm}

By \eqref{eq:compact} the law of the limit in (iii) does not change if all \(V_{s_i}(f_i)\) are replaced by \(-V_{s_i}(f_i)\). The proof gives more than convergence in law. Lemma~\ref{lem:L2} compares the averages of \(n(R)^{-1}U_\pm\) in \(L^2\) with those of the exponential of a smooth average of the same height function, up to one sign \(\varsigma\in\{\pm1\}\) that depends on nothing.

The scaling dimension of \(U_\pm\) is therefore \(\frac34\), and the pair correlation decays like \(|v-w|^{-3/2+o(1)}\). The exponent \(\frac32\) is not put in by the definition of \(U_\pm\). It is the exponent of the electric operator of charge \(\pi\), and Theorem~\ref{thm:B} identifies the lattice field that carries it.

\subsection{Outside inputs}
\label{ssec:inputs}

We use three recent theorems. The first gives a Gaussian limit of \(h\), the second the \(\mathrm{SLE}_6\) limit of one percolation interface, and the third the one-arm exponent.

\begin{theorem}[OpenAI {\cite[Theorem 1.1(1)]{OA-GFF}}, case \(c=\sqrt3\)]
\label{thm:GFF}
The iterated limit that defines \(\Pz\) exists. There is a number \(\sigma^2\in(0,\infty)\) such that for each real smooth compactly supported \(g\) with \(\int g=0\), \(h_R(g)\) converges in law under \(\Pz\), as \(R\to\infty\), to a centered Gaussian variable of variance
\[
 -\frac{\sigma^2}{2\pi}\iint\log|z-z'|\,g(z)g(z')\,\dd z\,\dd z' .
\]
\end{theorem}

The theorem in \cite{OA-GFF} is stated for all \(0<c\le2\), for finite families of signed measures of total mass zero and finite energy, and with the value \(\sigma^2=2/\arccos\Delta\), which is \(3/\pi\) at \(\Delta=-\frac12\). For \(c\ge1\) the value is taken there from \cite[Theorems 4.3 and 4.4]{DKLM}. These show, for \(1\le c\le2\), that a scaling limit of the height that is a multiple of the free field must have this variance. The proof of Theorem 4.3 uses a proposition that is stated there without proof, with references to the literature \cite[Proposition 25.1]{DKLM}. We do not use the value, only the existence of the limit with some finite positive \(\sigma^2\). At \(\Delta=-\frac12\) we obtain the value from percolation instead (Section~\ref{ssec:variance}):

\begin{proposition}[Variance]
\label{prop:variance}
In Theorem~\ref{thm:GFF}, \(\sigma^2=3/\pi\). So the limit variance is \(K(g,g)\).
\end{proposition}

The proof in \cite{OA-GFF} works with a state that is built from nearly balanced tori. Its identification with the plane law \(\Pz\) is completed in \cite{Pei}, from two properties of this state that are stated in \cite{OA-GFF}. So Theorem~\ref{thm:GFF} rests on both manuscripts.

\begin{theorem}[OpenAI {\cite[Theorem 1.1(i)]{OA-FK}}, case \(q=1\)]
\label{thm:SLE}
Let \(D\) be a bounded Jordan domain with distinct boundary points \(a,b\), and let \(D_n\) be lattice approximations of \((D;a,b)\) at mesh \(\delta_n\to0\). In critical bond percolation in \(D_n\) with one boundary arc wired and the other free, the interface from \(a_n\) to \(b_n\) converges in law to chordal \(\mathrm{SLE}_6\) from \(a\) to \(b\) in \(D\), for the uniform distance of curves up to reparametrization.
\end{theorem}

The exact form of the approximation and of the boundary conditions is recalled in Section~\ref{sec:twoarm}, where the theorem is used for one square.

\begin{theorem}[OpenAI {\cite[Corollary 1.3, (1.6)]{OA-FK}}]
\label{thm:onearm}
In critical bond percolation on the square lattice the probability that the origin is joined by an open path to distance \(R\) is \(R^{-5/48+o(1)}\) as \(R\to\infty\). For every \(k\ge1\) and every large fixed \(r\) the probability of \(2k\) arms of alternating colours between distances \(r\) and \(R\) is \(R^{-(4k^2-1)/12+o(1)}\).
\end{theorem}

We use only the lower bound for one arm, and only for the inequality \(\sigma^2\le3/\pi\). With Lemma~\ref{lem:pairsize} the cases \(k=1,2\) of the second statement also give part (i) of Theorem~\ref{thm:B} at once. Our proof of (i) is independent of it. For the rest of the proof we need a bound for two arms that is uniform in the inner radius (Section~\ref{sec:twoarm}).

\inputstatus

Apart from these three theorems, everything is proved here or taken from published work on critical percolation and SLE. Theorem~\ref{thm:A} uses none of the three theorems, apart from the existence of the plane limit, which we also obtain directly along even \(M\) and \(L\).

\paragraph{Change since version 2.} Only the account of the status of \cite{OA-FK} has changed. In the reply to the audit, a remark on the cost at the boundary point in (9.7) is removed, because it is not a separate reason, and a sentence on the further checks of the audit is added. The remark on Lemma~14.1 now says that its proof contains the estimate which removes the circle. Version 2 differed from version 1 only in the same account and in the abstract. The theorems and proofs are the same in all versions.

\subsection{What was known}

The exponent \(\frac32\) is a classical prediction. The two-point function of the \(z\)-component of the spin in the XXZ chain has a staggered part with exponent \(1/\eta_{\rm XXZ}\), \(\eta_{\rm XXZ}=\frac1\pi\arccos\Delta\) with our sign of \(\Delta\), found by Luther and Peschel \cite{LP}. At \(\Delta=-\frac12\) it is \(\frac32\). Kadanoff and Brown \cite{KB}, den Nijs \cite{dN} and Nienhuis \cite{Nie} developed the Coulomb gas description with its electric and magnetic charges. Lukyanov \cite{Luk} and Lukyanov and Terras \cite{LT} predicted the amplitude of the staggered term in the spin chain, that is for two arrows in one row of the lattice model. The field \(U_\pm\) is another observable, and that amplitude is not the one of \(n(R)\). Theorem~\ref{thm:B} contains a rigorous form, at \(\Delta=-\frac12\), of the statement that the staggered part of the arrow field is an exponential of the free field. It concerns \(\Ss_v\), the average of the four staggered arrows at a vertex, and not the arrow on one edge. For small \(|\Delta|\) the staggered part of the two-point function was obtained by renormalization group methods. Falco \cite{Fal} derived it for the arrows of the six-vertex model. Rigorous results are due to Benfatto and Mastropietro for the XXZ chain, see \cite[(7)--(9)]{BM} and the references there, and to Giuliani, Mastropietro and Toninelli \cite[Theorem~1]{GMT} for weakly interacting dimers. These results concern pairs of points and a neighbourhood of the free-fermion point.

The coupling of the six-vertex and random-cluster models is due to Baxter, Kelland and Wu \cite{BKW}. For the plane see Lis \cite{Lis}. The Gaussian limit of the height was proved by Duminil-Copin, Kozlowski, Lammers and Manolescu \cite{DKLM} for \(\sqrt3\le c\le2\) and, with the exact law and the range that we use, in \cite{OA-GFF}. In simply connected domains it is due to Averous, Duminil-Copin, He, Lammers and Manolescu \cite{ADHLM}.

The closest rigorous results on electric operators concern other observables or other values of \(\Delta\). Chen and Kong \cite{CK} proved that the Ashkin--Teller polarization at \(\Delta=-1/\sqrt2\) converges to a Wick cosine of the free field. This observable lives on a face and carries half of our charge. They note that their cancellation argument does not reach percolation \cite[Remark 1.9]{CK}. Chen and Xia \cite{CX} treat spin correlations of the four-state model. Dubédat \cite[Theorem 24]{Dub} proved asymptotics of electric correlators of dimer heights, at the free-fermion point. For the heights coupled to the critical random-cluster model with \(1\le q<4\), a Coulomb gas formula for characteristic functions, at points on one line and for a range of charges, is in \cite[Proposition 5.1]{OA-NOM}. In \cite[Proposition 7.2]{OA-NOM} two charges sit at adjacent faces, and their correlation with distant compensating charges has sharp asymptotics with a nonzero constant. On the triangular lattice Camia \cite{Cam} and Camia and Feng \cite{CF1,CF2} constructed percolation fields of dimensions \(\frac5{48}\) and \(\frac54\), and Garban, Pete and Schramm \cite{GPS} the scaling limit of the counting measure of pivotal points. We found no earlier version of Theorem~\ref{thm:A}. We also found no earlier proof, away from the free-fermion point, that all correlations of a function of the arrows at one vertex converge to those of an electric operator.

The proof needs an upper bound for the two-arm probability of bond percolation on \(\Z^2\), with exponent \(\frac14\) up to \(o(1)\). For bond percolation on \(\Z^2\) and a fixed inner radius the exponent is stated in \cite[Corollary 1.3, (1.6)]{OA-FK}. The bound that we need, uniform in both radii, is contained in \cite[Lemma 5.5]{OA-NOM}, where it is shown for all \(1\le q<4\) together with a matching lower bound. On the triangular lattice it is due to Smirnov and Werner \cite{SW}. We include a short derivation from Theorem~\ref{thm:SLE}, because it uses less.

In the physics literature the coupling constant of the Coulomb gas is fixed by an exactly known critical exponent or by requiring that the operator that weights the loops be marginal; see Kondev \cite{Kon}. Our proof of Proposition~\ref{prop:variance} is a rigorous version of the first method, with the arm exponents of percolation as the known exponents. The relation between the variance and the one-arm exponent, through a charge that gives weight zero to the loops around a point, is used in the opposite direction in \cite[Section~5]{OA-NOM}: there the variance is an input and the one-arm exponent is a conclusion, for \(1\le q<4\). The author's paper \cite{PeiN} also goes in that direction, and we do not use it here because this would be circular. For weakly interacting dimers, Giuliani, Mastropietro and Toninelli \cite[Theorem~2]{GMT} proved that the variance equals a critical exponent of the dimer correlations. We found no earlier derivation of the value of the variance from arm exponents.

\subsection{Outline of the proof}

\paragraph{Percolation form.} The arrows can be generated from percolation by orienting each loop with complex weights \(\ee^{\pm\ii\pi/3}\). In this representation \(U_+(v)\) may be replaced by the sign \(\omega_v=\pm1\) of the bond \(v\), and \(U_-\) by \(\omega_v+S'_v\), where \(S'_v=-2\ii\eta\,\Ss_v\) measures the orientation of the loops at \(v\). Averaging over the state of the bond at \(w\) leaves a monotone function, and this gives Theorem~\ref{thm:A}.

\paragraph{Two different costs.} Surround \(v\) by a box of radius \(r\). A mark \(\omega_v\) can influence the outside only if four strands of loops cross the box around it, which has the probability \(\pi_4\) of four arms. A mark \(S'_v\) has mean zero by a colour symmetry unless a strand passes \(v\) and leaves the box, which has the two-arm probability \(\pi_2\). So a word with \(k_+\) marks \(\omega\) and \(k_-\) marks \(S'\) is at most \(C^k\pi_4^{k_+}\pi_2^{k_-}\). For neutral words this is the correct order \((\pi_2\pi_4)^{k/2}\) of \(n(R)^k\).

\paragraph{Smeared charges.} Theorem~\ref{thm:GFF} controls the exponential \(D_-^t(w)=\ee^{-\ii\pi h(\rho)}\) of an average of \(h\) at a macroscopic scale \(t\) around \(w\). We compare it with \(S'_w\). Seen from far away, both are described by one strand that passes through a small region and has a colour on each side. A coupling shows that at a large distance the strand forgets where it started. So \(D_-^t(w)\approx b(t)\,S'_w\) inside any correlation, with a relative error that is a power of \(t\). The number \(b(t)\) depends on nothing else.

\paragraph{The exponents that make the error small.} To use this approximation the error must be smaller than the Gaussian value, which is of order \(t^{3/4}\). The error is \(t^\beta\) times a bound for \(D_-^t\) that comes from absolute values. This bound is \(t^{1/2}\) from the loops at scale \(t\), times \(t^{1/4}\) from the two arms. The product is again \(t^{3/4}\), up to \(t^{-\varepsilon}\), and the factor \(t^\beta\) remains. The number \(\frac14\) needs Theorem~\ref{thm:SLE}. The number \(\frac12\) is \(\pi\sigma^2/6\). It comes from Theorem~\ref{thm:GFF}, applied to a set of charges in which every loop has a positive weight with high probability.

\paragraph{The variance.} The same comparison of charges determines \(\sigma^2\). For an unknown \(\sigma^2\) the Gaussian value of a pair of smeared charges is of order \(t^{\pi\sigma^2/4}\), and the bound by absolute values is \(t^{\pi\sigma^2/6}\cdot t^{1/4-\varepsilon}\). So \(\sigma^2\ge3/\pi\). A loop with charge close to \(-\frac{5\pi}6\) has a small positive weight, and the Gaussian value of such charges is at least a constant times the probability that no loop surrounds one of them, which is the one-arm probability, times local weights that are known from the first comparison. This gives \(\frac{5\pi}{144}\sigma^2\le\frac5{48}\), that is \(\sigma^2\le3/\pi\).

\paragraph{Conclusion.} Replacing first one and then the other point by a smeared charge gives the pair limit. The normalization \(b(t)\) cancels against \(n(R)\). An \(L^2\) comparison of \(U_\pm\) with \(D_\pm^t\) then gives the averaged fields, and the comparison of nearby points gives sharp points.

\subsection{What is not proved}

The amplitude \(\lim R^{3/4}n(R)\) is not computed, and we do not prove that it exists. We do not determine the sign \(\varsigma\) in the \(L^2\) comparison of Lemma~\ref{lem:L2}. It plays no role in Theorem~\ref{thm:B}. Magnetic defects (split edges), height currents at a point and tori are not considered. The value \(\Delta=-\frac12\) enters through the independence of the tiles. For other \(\Delta\) with a random-cluster representation the same scheme would need mixing estimates in place of independence.

\paragraph{Conventions.} \(C,c,\beta>0\) are constants that may change from line to line. They are absolute unless an index shows a dependence. The letter \(c\) for a constant should not be confused with the weight \(c=\sqrt3\). We write \(x\asymp y\) if \(cy\le x\le Cy\). \emph{Lattice units} are those of \(\Z^2\), and \(R\) is the number of lattice units in one macroscopic unit.

\section{Tiles, loops and notation}
\label{sec:defs}

\paragraph{Tiles.} The \emph{tile} of a vertex \(v\in\Z^2\) is the unit square centred at \(v\). Its corners are the centres of the four faces at \(v\), two primal and two dual at opposite corners. The primal bond \(v\) is the diagonal between the primal corners, and the dual bond is the other diagonal. The dual bond is open if and only if the primal bond is closed. Each tile carries two \emph{strands}, which join the midpoints of its sides in pairs. If \(v\) is open the strands cut off the two dual corners. If \(v\) is closed they cut off the two primal corners (Figure~\ref{fig:tile}). Tiles are open or closed with probability \(\frac12\), independently. \(\PP\) is this law and \(\E\) its expectation. Put \(\omega_v=1\) if \(v\) is open and \(\omega_v=-1\) if it is closed.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.55,line width=0.7pt]
\foreach \x in {0,2.6}{
 \draw[gray!70] (\x,0) rectangle ++(1,1);
 \fill[ink] (\x,0) circle (1.6pt) (\x+1,1) circle (1.6pt);
 \draw[dualc,fill=white] (\x+1,0) circle (1.7pt) (\x,1) circle (1.7pt);}
\draw[ink,line width=1.3pt] (0,0)--(1,1);
\draw[dualc,dashed,line width=1.1pt] (3.6,0)--(2.6,1);
\draw[line width=0.9pt] (0.5,1) arc (0:-90:0.5);
\draw[line width=0.9pt] (0.5,0) arc (180:90:0.5);
\draw[line width=0.9pt] (3.1,0) arc (0:90:0.5);
\draw[line width=0.9pt] (3.1,1) arc (180:270:0.5);
\node[font=\small] at (0.5,-0.28) {open, \(\omega_v=1\)};
\node[font=\small] at (3.1,-0.28) {closed, \(\omega_v=-1\)};
\end{tikzpicture}
\caption{The two states of a tile. Full dots are primal corners, circles are dual corners. In the open state the primal bond is present and the strands cut off the dual corners. In the closed state the dual bond (dashed) is present.}
\label{fig:tile}
\end{figure}

\paragraph{Loops.} The strands of all tiles form disjoint simple closed curves in the plane, the \emph{loops}. Almost surely all open and all dual clusters are finite \cite[Section 11.7]{Gri}, so every loop is finite. Each loop runs between one open cluster and one dual cluster, its two \emph{banks}. A single vertex without open bonds counts as an open cluster, and similarly for dual clusters. For a loop \(\ell\) let \(\Int\ell\) be its interior. We say that a face is in \(\Int\ell\) if its centre is. Let \(\kappa_\ell=1\) if the inner bank of \(\ell\) is dual, and \(\kappa_\ell=-1\) if it is primal. A strand \emph{visits} a tile if it has a piece in it.

The law of the loops is invariant under all translations by \(\Z^2\) and under quarter turns about a vertex or a face centre, because all tiles are independent and fair. An odd translation or a quarter turn about a vertex exchanges the primal and the dual faces. It keeps the loops and changes the sign of all \(\kappa_\ell\).

\paragraph{Orientations.} Give each loop a formal orientation \(\xi_\ell\in\{1,-1\}\), \(1\) for counterclockwise, with the complex weight \(\ee^{\ii\pi\xi_\ell/3}\). The two weights add up to one. The orientation puts arrows on the edges of \(\Z^2\), since each edge is crossed by exactly one side of a tile and thus lies on exactly one loop, and these arrows satisfy the ice rule. The height increment between two faces is
\begin{equation}
 \label{eq:heightloops}
 h(x)-h(y)=\sum_\ell\xi_\ell\bigl(\one_{\{x\in\Int\ell\}}-\one_{\{y\in\Int\ell\}}\bigr).
\end{equation}
Let \(F\) be a function of the arrows on a finite set of edges. At fixed percolation configuration \(\omega\) let \(\BB(F)\) be the sum of \(F\) over the orientations of the loops through these edges, with the product of their weights. The sum has at most \(2^m\) terms of modulus at most \(\sup|F|\), where \(m\) is the number of edges. If \(F\) depends on \(\xi_\ell\) only through a factor \(\ee^{\ii\alpha\xi_\ell}\), then the loop \(\ell\) contributes
\begin{equation}
 \label{eq:cw}
 \cw(\alpha)=\ee^{\ii(\frac\pi3+\alpha)}+\ee^{-\ii(\frac\pi3+\alpha)}=2\cos\bigl(\tfrac\pi3+\alpha\bigr).
\end{equation}
So \(\cw(0)=1\), \(\cw(\alpha+\pi)=-\cw(\alpha)\) and \(\cw(-\frac{2\pi}3)=1\). We also need \(\BB(\xi_\ell)=\ee^{\ii\pi/3}-\ee^{-\ii\pi/3}=\ii\sqrt3\).

\paragraph{Boxes and arcs.} \(|\cdot|\) is the Euclidean norm and \(|\cdot|_\infty\) the maximum norm. \(B(w,r)\) is the set of tiles \(v\) with \(|v-w|_\infty\le r\), and \(A(w;r,r')=B(w,r')\setminus B(w,r)\). We use the same symbols for the unions of these tiles. The quarter turn about \(w\) maps \(B(w,r)\) to itself. An \emph{arc} of a box is a maximal piece of a loop in the box with both ends on its boundary. A strand \emph{crosses} \(A(w;r,r')\) if it is a piece of a loop in \(A(w;r,r')\) with one end on \(\partial B(w,r)\) and one end on \(\partial B(w,r')\).

\paragraph{Smooth tests.} For a bounded function \(g\) with compact support and a loop \(\ell\) let \(g(\Int\ell)\) be the integral of \(g\) over the faces in \(\Int\ell\). The height is constant on faces, so \(\int h\,g\) is a finite combination of heights. If \(\int g=0\), then \eqref{eq:heightloops} and \eqref{eq:cw} give
\begin{equation}
 \label{eq:Bexp}
 \BB\bigl(\ee^{\ii\int hg}\bigr)=\prod_\ell\cw\bigl(g(\Int\ell)\bigr).
\end{equation}
Only finitely many factors differ from one, because a loop that surrounds the support of \(g\), or contains none of it, contributes \(\cw(0)=1\).

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
symbol & meaning & place\\
\midrule
\(\omega_v\), \(\Ss_v\), \(\Rs_v\) & state of the bond \(v\); local functions of the arrows & \S\ref{sec:intro}, \S\ref{sec:defs}\\
\(\xi_\ell\), \(\kappa_\ell\) & orientation of a loop; \(+1\) if its inner bank is dual & \S\ref{sec:defs}\\
\(\BB\), \(\cw(\alpha)\) & weighted sum over orientations; weight of a loop with charge \(\alpha\) & \S\ref{sec:defs}\\
\(\pi_2,\pi_4\) & probabilities of two and of four crossing strands & \S\ref{sec:perc}\\
\(\Nst(y,\sigma)\) & number of strands that cross \(A(y;\sigma,2\sigma)\) & \S\ref{sec:perc}\\
\(S'_w\) & \(-2\ii\eta\,\Ss_w=U_-(w)-U_+(w)\) & \S\ref{sec:thmA}\\
\(\rho_w^t\), \(D_\pm^t(w)\) & smooth average at scale \(t\) around \(w\); its exponential & \S\ref{sec:smeared}\\
\(M_\pm(t)\) & size of \(D_\pm^t\) in absolute value, from loops at small scales & \S\ref{sec:smeared}\\
\(\mathfrak a_X,\mathfrak b_X\) & coefficients of a letter with one marked arc & \S\ref{sec:responses}\\
\(b(t)\) & ratio of \(D_-^t(w)\) and \(S'_w\) seen from far away & \S\ref{sec:forget}\\
\bottomrule
\end{tabular}
\caption{Main notation.}
\label{tab:notation}
\end{table}

\section{Percolation estimates}
\label{sec:perc}

\subsection{Facts from the literature}

Critical bond percolation on \(\Z^2\) is the random-cluster model with \(q=1\). We quote the following facts. All statements hold for open and for dual paths, by duality. Radii that are not integers are rounded down, and \(\pi_{2j}(r,r')=1\) if \(r\ge r'\).

\begin{itemize}
\item[(F1)] \emph{Crossings of rectangles} \cite[Section 11.7]{Gri}. For each \(M\) there is \(\eta_0(M)>0\) such that every rectangle, in any position, with side ratio at most \(M\) and shorter side at least \(10\) contains an open path that joins its two shorter sides, with probability at least \(\eta_0(M)\). In \cite{Gri} the rectangles are parallel to the lattice. A rectangle in another position is covered by such rectangles, and one uses (F2). A more general statement is \cite[Theorem 1.2]{DMT}.
\item[(F2)] \emph{Correlation inequalities.} Harris' inequality (FKG): increasing events are positively correlated. The inequality of van den Berg and Kesten \cite{BK}, \cite[Theorem (2.12) and (2.17)]{Gri}: the probability that open paths from given classes \(\Pi_1,\dots,\Pi_k\) exist on disjoint sets of bonds is at most the product of the probabilities. Reimer's inequality \cite{Rei}, \cite[Theorem (2.19)]{Gri}: the same bound for the disjoint occurrence of arbitrary events.
\item[(F3)] \emph{Arms.} An arm is an open or a dual path that crosses an annulus. For \(j=1,2\) let \(\pi_{2j}(r,r')\) be the probability that at least \(2j\) strands cross \(A(w;r,r')\). This is the probability of \(2j\) disjoint arms of alternating colours. There are \(c,C>0\) such that for \(1\le r\le r'\le r''\) and \(j=1,2\)
\begin{equation}
 \label{eq:quasi}
 \pi_{2j}(r,r'')\le\pi_{2j}(r,r')\,\pi_{2j}(r',r'')\le C\,\pi_{2j}(r,r'').
\end{equation}
At the cost of an absolute factor one can require that the arms are well separated at both ends and that their ends lie in prescribed disjoint intervals of the inner and outer boundary, of lengths comparable to the radii. \cite[Propositions 6.2, 6.3, 6.5]{DMT}; for independent percolation this goes back to Kesten \cite{Kes}, see also \cite{Nol}.
\item[(F4)] \emph{Three arms in a half plane} \cite[Proposition 6.6, (6.7)]{DMT}. In a half plane whose boundary is parallel to the bonds, the probability of three arms of alternating colours, in either of the two orders, from distance \(r\) to distance \(r'\) of a boundary point is at most \(C(r/r')^2\).
\end{itemize}

Here is the relation between strands and arms. Suppose that some strand crosses an annulus. Between two consecutive crossing strands lie arms of one colour, their common banks, and the colours alternate. So the number of crossing strands is even. If it is \(2j\), then there are \(j\) disjoint open and \(j\) disjoint dual arms. Conversely \(2j\) alternating arms force at least \(2j\) crossing strands.

The box shapes in \cite{DMT} have sides parallel to the bonds, and ours are rotated by \(45^\circ\). This only changes constants in (F3), by separation of arms. In (F4) the direction matters for the statement, and we use it only for sides parallel to the bonds.

\paragraph{Consequences.} By (F1) and (F2) an annulus of ratio two contains an open circuit with probability at least \(c\), and also a dual one. Independence of disjoint annuli gives, for \(1\le r\le r'\),
\begin{align}
 \label{eq:onearm}
 &\PP\bigl(\text{an open path joins }B(z,r)\text{ to }\partial B(z,r')\bigr)\le C(r/r')^{c},\\
 \label{eq:circuit}
 &\PP\bigl(\text{no loop in }A(z;r,r')\text{ surrounds }B(z,r)\bigr)\le C(r/r')^{c}.
\end{align}
For \eqref{eq:circuit} note that a loop lies between an open circuit in \(A(z;s,2s)\) and a dual circuit in \(A(z;2s,4s)\). There is \(\varepsilon_0>0\) with
\begin{equation}
 \label{eq:four}
 \pi_4(r,r')\le C(r/r')^{\varepsilon_0}\,\pi_2(r,r')\qquad(1\le r\le r').
\end{equation}
Indeed four alternating arms are the disjoint occurrence of an open and a dual arm and of another open arm. Apply Reimer's inequality and \eqref{eq:onearm}. Finally \(\pi_{2j}(r,r')\ge c(r/r')^C\) by \eqref{eq:quasi}, and changing a radius by a bounded factor changes \(\pi_{2j}\) by a bounded factor.

\subsection{Numbers of strands}

Let \(\Nst(y,\sigma)\) be the number of strands that cross \(A(y;\sigma,2\sigma)\), for \(y\in\Z^2\) and an integer \(\sigma\ge1\).

\begin{lemma}
\label{lem:strands}
\(\Nst(y,\sigma)\le C_0\sigma\), and \(\sup_{y,\sigma}\E\,\Lambda^{\Nst(y,\sigma)}<\infty\) for every \(\Lambda\ge1\).
\end{lemma}

\begin{proof}
The first bound holds because crossing strands have different ends on \(\partial B(y,\sigma)\). Let \(\Nst(y,\sigma)\ge2m\), \(m\ge1\). Then \(m\) open paths on disjoint sets of bonds cross \(A(y;\sigma,2\sigma)\). Put \(s=\lceil\sigma/m\rceil\). At most \(C_1m\) boxes \(B(z_i,s)\) with \(z_i\in\partial B(y,\lceil3\sigma/2\rceil)\) cover the tiles at maximum distance \(\lceil3\sigma/2\rceil\) from \(y\). Each of the \(m\) paths meets one of these boxes and leaves \(B(z_i,\sigma/4)\) if \(\sigma\) is large. By \eqref{eq:onearm} this has probability at most \(C(s/\sigma)^c\le C'm^{-c}\) for one box, since \(m\le C_0\sigma\). If \(s>\sigma/4\) this is trivial. There are at most \(\binom{C_1m+m}{m}\le2^{(C_1+1)m}\) ways to assign boxes to the \(m\) paths, up to order. By the inequality of van den Berg and Kesten, \(\PP(\Nst(y,\sigma)\ge2m)\le(C''m^{-c})^m\). This decays faster than any exponential, uniformly in \(y\) and \(\sigma\). For bounded \(\sigma\) the first bound is enough.
\end{proof}

We often change the law \(\PP\) by a density that is a product of loop weights. The next lemma keeps the number of strands under control away from the places where the weights are concentrated. It is stated for the plane and also for tori.

\begin{lemma}[Tilted laws]
\label{lem:tilt}
Consider the tiles of the plane or of a torus. Let \(A\ge2\), and let \(W\ge0\) be a function of the configuration with \(0<\E W<\infty\), and let \(\widetilde\E F=\E[FW]/\E W\). Let \(\mathcal G\) be a set of pairs \((y,\sigma)\) such that \(B(y,4\sigma)\) is an embedded box, and
\begin{itemize}
\item[(H1)] if \((y,\sigma)\in\mathcal G\) and two configurations \(\omega,\omega'\) differ only on \(B(y,2\sigma)\), then \(W(\omega)\le A^{\Nst^+}W(\omega')\), where \(\Nst^+\) is the number of strands that cross \(A(y;2\sigma,4\sigma)\);
\item[(H2)] if \((y,\sigma)\in\mathcal G\), \(\sigma\ge16\) and \(|y'-y|_\infty=3\sigma\), then \((y',\lceil\sigma/8\rceil)\in\mathcal G\).
\end{itemize}
Then for \((y,\sigma)\in\mathcal G\):
\begin{itemize}
\item[(a)] \(\widetilde\E\,\Lambda^{\Nst(y,\sigma)}\le C_{\Lambda,A}\) for every \(\Lambda\ge1\), with \(C_{\Lambda,A}\) independent of \(W\) and \(\mathcal G\);
\item[(b)] \(\widetilde\PP(Q)\le C_A\,\PP(Q)\) for every event \(Q\) that depends only on the tiles in \(B(y,2\sigma)\).
\end{itemize}
\end{lemma}

\begin{proof}
Let \((y,\sigma)\in\mathcal G\), \(\sigma\ge16\), \(\sigma'=\lceil\sigma/8\rceil\). A strand that crosses \(A(y;2\sigma,4\sigma)\) visits a tile at maximum distance \(3\sigma\) from \(y\). At most \(n_1\) boxes \(B(y'_j,\sigma')\) with \(|y'_j-y|_\infty=3\sigma\) cover these tiles, \(n_1\) absolute. The strand has an end at distance at least \(\sigma-1\) from the visited tile, so it leaves \(B(y'_j,2\sigma')\), and it contains a strand that crosses \(A(y'_j;\sigma',2\sigma')\). Hence
\begin{equation}
 \label{eq:Nplus}
 \Nst^+\le\sum_{j\le n_1}\Nst(y'_j,\sigma'),\qquad(y'_j,\sigma')\in\mathcal G .
\end{equation}

(a) We may assume \(\Lambda\ge A^{n_1}\). For \(\sigma_0\ge16\) let \(\psi(\sigma_0)\) be the supremum of \(\widetilde\E\,\Lambda^{\Nst(y,\sigma)}\) over \((y,\sigma)\in\mathcal G\) with \(\sigma\le\sigma_0\). It is finite, since \(\Nst\le C_0\sigma_0\). By Lemma~\ref{lem:strands} choose \(k\) with \(\E[\Lambda^{\Nst(y,\sigma)};\Nst(y,\sigma)>k]\le\frac12\) for all \(y,\sigma\). Let \((y,\sigma)\in\mathcal G\) with \(16\le\sigma\le\sigma_0\). Condition on the tiles outside \(B(y,2\sigma)\). These determine \(\Nst^+\), and by (H1) the largest value of \(W\) over the tiles in \(B(y,2\sigma)\) is at most \(A^{\Nst^+}\) times the smallest. So
\[
 \E\bigl[\Lambda^{\Nst(y,\sigma)}\one_{\{\Nst(y,\sigma)>k\}}W\bigr]\le\tfrac12\,\E\bigl[A^{\Nst^+}W\bigr].
\]
With \eqref{eq:Nplus} and Hölder's inequality,
\[
 \widetilde\E\,\Lambda^{\Nst(y,\sigma)}\le\Lambda^k+\tfrac12\widetilde\E\,A^{\Nst^+}\le\Lambda^k+\tfrac12\max_j\widetilde\E\,A^{n_1\Nst(y'_j,\sigma')}\le\Lambda^k+\tfrac12\psi(\sigma_0).
\]
For \(\sigma\le16\) the expectation is at most \(\Lambda^{16C_0}\). Hence \(\psi(\sigma_0)\le\Lambda^{16C_0}+2\Lambda^k\), which does not depend on \(\sigma_0\).

(b) In the same way \(\E[\one_QW]\le\PP(Q)\,\E[A^{\Nst^+}W]\), and \(\widetilde\E\,A^{\Nst^+}\le C_A\) by \eqref{eq:Nplus} and (a), or by \(\Nst^+\le C\) if \(\sigma<16\).
\end{proof}

The next lemma provides the families \(\mathcal G\) for products of loop weights in the plane.

\begin{lemma}[Charged discs]
\label{lem:charged}
Let \(\Delta_1,\dots,\Delta_k\) be discs in the plane, \(0<m_0\le1\), and let \(W=\prod_\ell w(\ell)\) with \(w(\ell)\in[m_0,2]\). Suppose that \(w(\ell)=1\) unless \(\ell\) meets or surrounds one of the discs, and that there is a box \(B_0\supset\bigcup_i\Delta_i\) such that \(w(\ell)=1\) if \(\ell\) surrounds \(B_0\). Then \(0<\E W<\infty\), and \emph{(H1)} with \(A=2/m_0\) and \emph{(H2)} hold for
\[
 \mathcal G=\bigl\{(y,\sigma):\dist(y,\Delta_i)\ge32\sigma\text{ for all }i\bigr\}.
\]
\end{lemma}

\begin{proof}
Let \(2B_0\) be the box with the same centre and twice the side. A loop with \(w(\ell)\ne1\) is contained in \(2B_0\) or contains a strand that crosses \(2B_0\setminus B_0\). So the number of these loops is bounded by a constant plus a strand number, and \(\E W\) is finite and positive by Lemma~\ref{lem:strands}. (H1): a loop with weight \(\ne1\) that meets \(B(y,2\sigma)\) meets or surrounds a disc \(\Delta_i\), and \(\Delta_i\) lies outside \(B(y,4\sigma)\). So the loop is not contained in \(B(y,4\sigma)\), and it contains two strands that cross \(A(y;2\sigma,4\sigma)\). There are at most \(\Nst^+/2\) loops of this kind, for \(\omega\) and also for \(\omega'\). The other loops with weight \(\ne1\) are the same in \(\omega\) and \(\omega'\). So \(W(\omega)\le(2/m_0)^{\Nst^+/2}W(\omega')\). (H2): \(\dist(y',\Delta_i)\ge32\sigma-3\sqrt2\,\sigma\ge27\sigma\ge32\lceil\sigma/8\rceil\) for \(\sigma\ge16\).
\end{proof}

\section{Loops and heights in the plane}
\label{sec:identity}

\subsection{The identity}

Let \(M\ge L\ge4\) be even and \(\mathbb T=(\Z/M\Z)\times(\Z/L\Z)\), with the chessboard colouring of its faces. The \emph{balanced torus law} gives an arrow configuration that satisfies the ice rule a probability proportional to \(\sqrt3^{\#\text{alternators}}\), restricted to the configurations in which each of the \(M\) columns of horizontal edges \(\{((x,y),(x+1,y)):y\in\Z/L\Z\}\) contains \(L/2\) left and \(L/2\) right arrows. An alternator is a vertex at which both horizontal arrows point inward or both point outward. This is the law of \cite[Section 1.1]{OA-GFF}, and \(\Pz\) is its limit in the local weak topology, as \(M\to\infty\) and then \(L\to\infty\).

The function \(U_+(v)\) depends on the arrows at \(v\) only and can be read on the torus. Let \(F\) be a bounded function of the arrows on a finite set of edges of \(\Z^2\).

\begin{proposition}
\label{prop:identity}
For distinct vertices \(v_1,\dots,v_k\), \(k\ge0\),
\begin{equation}
 \label{eq:identity}
 \Ez\Bigl[F\prod_{i=1}^kU_+(v_i)\Bigr]=\E\Bigl[\prod_{i=1}^k\omega_{v_i}\;\BB(F)\Bigr].
\end{equation}
The balanced torus laws converge locally to \(\Pz\) as \(L\to\infty\) along even numbers, uniformly in even \(M\ge L\).
\end{proposition}

\begin{proof}
\emph{Step 1: weights.} The tiles and strands on \(\mathbb T\) are defined as in Section~\ref{sec:defs}. Take a tile configuration \(\omega\) and an orientation of each loop. A loop passes the midpoint of a side of a tile along the edge of \(\mathbb T\) that crosses this side. This gives an arrow on every edge, and the arrows satisfy the ice rule. Each strand makes a quarter turn in its tile. Give it the weight \(\ee^{\ii\pi/12}\) if it turns left and \(\ee^{-\ii\pi/12}\) if it turns right.

Fix the arrows at a vertex \(v\). At an alternator both pairings of the tile are compatible with the arrows. In one of them both strands turn left, with weight \(\ee^{\ii\pi/6}\), and in the other both turn right, with weight \(\ee^{-\ii\pi/6}\). A strand that turns left cuts off a corner on its left, and the face on the left is the higher one. So the pairing with the left turns cuts off the two higher faces. The open state cuts off the two dual faces. If \(\Ss_v=1\) the dual faces are higher, and if \(\Ss_v=-1\) the primal ones are. Hence the open state has weight \(\ee^{\ii\pi\Ss_v/6}\) and the closed one \(\ee^{-\ii\pi\Ss_v/6}\). Their sum is \(2\cos\frac\pi6=\sqrt3\), and the sum with the additional factor \(\omega_v\) is \(2\ii\sin(\pi\Ss_v/6)=\ii\,\Ss_v=\sqrt3\,U_+(v)\), because \(\Rs_v=0\) and \(\sqrt3\,\eta=1\).

At any other vertex exactly one pairing is compatible with the arrows. One strand turns left and the other right, so the weight is \(1\). The corners that are cut off by the strands are the two opposite faces of different heights. If the primal faces have equal heights then the dual corners are cut off, and \(\omega_v=1=\Rs_v\). Otherwise \(\omega_v=-1=\Rs_v\). So in all cases
\[
 \sum_{\omega_v}\text{weight}(\omega_v)=W_v,\qquad\sum_{\omega_v}\omega_v\,\text{weight}(\omega_v)=W_v\,U_+(v),
\]
where \(W_v=\sqrt3\) at an alternator and \(W_v=1\) elsewhere, and the sums run over the compatible states.

A loop that bounds a disc on \(\mathbb T\) has four more left than right turns if it is oriented counterclockwise. Its weight is \(\ee^{\ii\pi\xi/3}\), with \(\xi=\pm1\) as in Section~\ref{sec:defs}. A loop that is not contractible has as many left as right turns, and its weight is \(1\) in both orientations.

\emph{Step 2: the balance condition.} All non-contractible loops of \(\omega\) are disjoint and simple. So they have the same homology class up to sign, \(\pm(a,b)\) with \(a,b\) relatively prime. Let \(\mathsf K(\omega)\) be their number. Every horizontal edge of one column lies on exactly one loop, and a contractible loop crosses the column an even number of times. So \(L\equiv\mathsf Ka\) modulo \(2\), and in the same way \(M\equiv\mathsf Kb\). Since \(a\) or \(b\) is odd, \(\mathsf K\) is even. The number of right minus the number of left arrows in a column is \(a\) times the sum of the orientations of the non-contractible loops relative to \((a,b)\). So the number \(\mathsf O(\omega)\) of balanced orientations of the non-contractible loops is \(1\) if \(\mathsf K=0\), \(2^{\mathsf K}\) if \(a=0\), and \(\binom{\mathsf K}{\mathsf K/2}\) if \(a\ne0\) and \(\mathsf K>0\). The two weights of a contractible loop add up to one. Summing over arrows, tiles and orientations in the two possible orders gives, with \(\widetilde\PP(\omega)=\mathsf O(\omega)\PP(\omega)/\E\,\mathsf O\) on the tiles of \(\mathbb T\),
\begin{equation}
 \label{eq:torusid}
 \mathbf E_{M,L}\Bigl[F\prod_iU_+(v_i)\Bigr]=\widetilde\E\Bigl[\prod_i\omega_{v_i}\,\overline F(\omega)\Bigr].
\end{equation}
Here \(\overline F(\omega)\) is the sum of \(F\) over the orientations of the contractible loops, with their weights, averaged over the balanced orientations of the other loops. If \(F\) depends on \(j\) edges then \(|\overline F|\le2^j\sup|F|\), since only loops through these edges matter and all other contractible loops give a factor one.

\emph{Step 3: the density \(\mathsf O\).} We verify the assumptions of Lemma~\ref{lem:tilt} for \(W=\mathsf O\), \(A=2\) and the set \(\mathcal G\) of all \((y,\sigma)\) with \(\sigma\le L/100\). (H2) is clear. Let \(\omega,\omega'\) differ only on \(B(y,2\sigma)\). A non-contractible loop that meets this box leaves \(B(y,4\sigma)\) and contains two strands that cross \(A(y;2\sigma,4\sigma)\). So at most \(\Nst^+/2\) non-contractible loops of \(\omega\) meet the box, the same holds for \(\omega'\), and all other non-contractible loops are common to both. If there is a common one, then the classes agree and \(|\mathsf K(\omega)-\mathsf K(\omega')|\le\Nst^+/2\). Since \(\binom{\mathsf K+2}{\mathsf K/2+1}\le4\binom{\mathsf K}{\mathsf K/2}\), \(\mathsf O(\omega)\le2^{\Nst^+/2}\mathsf O(\omega')\). If there is no common one, then \(\mathsf O(\omega)\le2^{\mathsf K(\omega)}\le2^{\Nst^+/2}\) and \(\mathsf O(\omega')\ge1\). This proves (H1). By Lemma~\ref{lem:tilt}(b), \(\widetilde\PP(Q)\le C\PP(Q)\) for every event \(Q\) that depends on the tiles of a box of radius at most \(L/100\).

\emph{Step 4: the limit.} Let \(B(0,m_0)\) contain the tiles \(v_i\) and all tiles at the edges on which \(F\) depends. Let \(m_0\le m\le n=\lfloor L/100\rfloor\). Let \(T_m\) be the event that a loop in \(A(0;m_0,m)\) surrounds \(B(0,m_0)\), and \(S_m\) the event that a loop in \(A(0;m,n)\) surrounds \(B(0,m)\). By \eqref{eq:circuit} and Step 3,
\[
 \widetilde\PP(T_m^c)+\PP(T_m^c)\le C(m_0/m)^c,\qquad\widetilde\PP(S_m^c)\le C(m/L)^c.
\]
On \(T_m\) all loops through the edges of \(F\) are contractible and lie in \(B(0,m)\), so \(\overline F=\BB(F)\), and \(\BB(F)\one_{T_m}\) is a function of the tiles in \(B(0,m)\). On \(S_m\) a change of tiles in \(B(0,m)\) affects only contractible loops, so \(\mathsf O\,\one_{S_m}\) does not depend on the tiles in \(B(0,m)\). By independence,
\[
 \widetilde\E\Bigl[\prod_i\omega_{v_i}\BB(F)\one_{T_m}\one_{S_m}\Bigr]=\E\Bigl[\prod_i\omega_{v_i}\BB(F)\one_{T_m}\Bigr]\,\widetilde\PP(S_m).
\]
So the right side of \eqref{eq:torusid} differs from that of \eqref{eq:identity} by at most \(C2^j\sup|F|\,\bigl((m_0/m)^c+(m/L)^c\bigr)\). Take \(m=\lfloor\sqrt{m_0L}\rfloor\). The difference tends to zero as \(L\to\infty\), uniformly in \(M\ge L\). With \(k=0\) this proves the convergence of the arrows. The limit is \(\Pz\), since the iterated limit exists by Theorem~\ref{thm:GFF} and can be taken along even \(M\).
\end{proof}

By the proposition the law \(\Pz\) of the arrows is invariant under all translations by \(\Z^2\). Theorem~\ref{thm:GFF} and \eqref{eq:identity} refer to the same law \(\Pz\).

\subsection{Smooth tests}

By \eqref{eq:Bexp} and \eqref{eq:identity}, \(\Ez\,\ee^{\ii h_R(g)}=\E\prod_\ell\cw(g_R(\Int\ell))\) if \(\int g=0\), where \(g_R(x)=R^{-2}g(x/R)\). Until Proposition~\ref{prop:variance} is proved we write
\[
 K_\sigma(g,g')=-\frac{\sigma^2}{2\pi}\iint\log|z-z'|\,g(z)g'(z')\,\dd z\,\dd z'
\]
with the number \(\sigma^2\) of Theorem~\ref{thm:GFF}. The next lemma allows tests that move with \(R\) and tests with \(\int g\in\pi\Z\).

\begin{lemma}
\label{lem:tests}
Let \(\mathsf D\subset\R^2\) be a disc.
\begin{itemize}
\item[(i)] \(\Ez\,h_R(\varphi)^2\le C_{\mathsf D}\sup|\varphi|^2\) for \(R\ge1\) and every bounded \(\varphi\) with support in \(\mathsf D\) and \(\int\varphi=0\).
\item[(ii)] Let \(g\) be smooth, \(g_R\to g\) uniformly, all with supports in \(\mathsf D\), and \(\int g_R=\int g\in\pi\Z\). Then
\[
 \Ez\,\ee^{\ii h_R(g_R)}\longrightarrow\one_{\{\int g=0\}}\,\ee^{-\frac12K_\sigma(g,g)}\qquad(R\to\infty).
\]
\end{itemize}
\end{lemma}

\begin{proof}
(i) Let \(a_\ell=\varphi_R(\Int\ell)\). The variable \(h_R(\varphi)^2\) is a bounded function of finitely many arrows. By \eqref{eq:heightloops}, \(h_R(\varphi)=\sum_\ell\xi_\ell a_\ell\) with finitely many nonzero \(a_\ell\). Since \(\BB(\xi_\ell\xi_{\ell'})=(\ii\sqrt3)^2=-3\) for \(\ell\ne\ell'\),
\[
 \BB\bigl(h_R(\varphi)^2\bigr)=\sum_\ell a_\ell^2-3\sum_{\ell\ne\ell'}a_\ell a_{\ell'}=4\sum_\ell a_\ell^2-3\Bigl(\sum_\ell a_\ell\Bigr)^2\le4\sum_\ell a_\ell^2 .
\]
If \(a_\ell\ne0\) then \(\ell\) meets \(R\mathsf D\). Let \(s\ge1\). The set \(R\mathsf D\) is covered by \(C_{\mathsf D}(R/s+1)^2\) boxes of radius \(\lceil s/10\rceil\), and a loop of diameter at least \(s\ge20\) that meets such a box contains a strand that crosses the annulus around it. By Lemma~\ref{lem:strands} the mean number of loops of diameter at least \(s\) that meet \(R\mathsf D\) is at most \(C_{\mathsf D}(R/s+1)^2\). For \(s<20\) this is clear. If the diameter of \(\ell\) is at most \(2s\) then \(|a_\ell|\le C\min(s/R,1)^2\sup|\varphi|\) up to a constant that depends on \(\mathsf D\). Summing over \(s=2^j\le R\), and using the bound for the number of loops of diameter at least \(R\), we get \(\E\sum_\ell a_\ell^2\le C_{\mathsf D}\sup|\varphi|^2\). By \eqref{eq:identity} this proves (i).

(ii) Since \(|\ee^{\ii h_R(g_R)}-\ee^{\ii h_R(g)}|\le|h_R(g_R-g)|\), (i) reduces the claim to \(g_R=g\). If \(\int g=0\) it is Theorem~\ref{thm:GFF}. Let \(\int g=\pi m\ne0\). Fix \(k\ge2\) and \(\Lambda\ge1\), and let \(g^1,\dots,g^k\) be translates of \(g\) by vectors \(e_{j}\) with mutual distances between \(\Lambda\) and \(k\Lambda\). Choose even vectors \(u_j\in\Z^2\) with \(|u_j-Re_j|\le2\) and let \(g_R^j\) be the translate of \(g\) by \(u_j/R\). By translation invariance under even vectors and the Cauchy--Schwarz inequality,
\[
 |\Ez\,\ee^{\ii h_R(g)}|^2=\Bigl|\Ez\,\frac1k\sum_j\ee^{\ii h_R(g_R^j)}\Bigr|^2\le\frac1{k^2}\sum_{j,l}\Ez\,\ee^{\ii h_R(g_R^j-g_R^l)} .
\]
For \(j\ne l\) the expectation on the right converges to \(\exp(-\frac12K_\sigma(g^j-g^l,g^j-g^l))\) as \(R\to\infty\), by the neutral case. Here \(K_\sigma(g^j-g^l,g^j-g^l)=2K_\sigma(g,g)-2K_\sigma(g^j,g^l)\) and \(-2K_\sigma(g^j,g^l)=\pi\sigma^2m^2\log\Lambda+O_{g,k}(1)\). Let \(R\to\infty\), then \(\Lambda\to\infty\). This gives \(\limsup_R|\Ez\,\ee^{\ii h_R(g)}|^2\le1/k\) for every \(k\).
\end{proof}

\section{The exact pair formula}
\label{sec:thmA}

\subsection{Reduction to percolation}

Put \(S'_w=U_-(w)-U_+(w)=-2\ii\eta\,\Ss_w\). By Proposition~\ref{prop:identity}, \(\Ez[U_+(v)U_+(w)]=\E[\omega_v\omega_w]=0\) for \(v\ne w\). This is the second formula of Theorem~\ref{thm:A}. For the first,
\[
 \Ez[U_+(v)U_-(w)]=\Ez[U_+(v)U_+(w)]+\Ez[U_+(v)S'_w]=\E[\omega_v\,\BB(S'_w)].
\]
The four pairs of a primal and a dual face at \(w\) correspond to the four sides \(e\) of the tile \(w\). Let \(\ell(e)\) be the loop through \(e\). It has the primal face on one side and the dual face on the other. If its inner bank is dual, then the dual face is higher by \(\xi_{\ell(e)}\), and otherwise it is lower by \(\xi_{\ell(e)}\). So the increment from the primal to the dual face is \(\kappa_{\ell(e)}\xi_{\ell(e)}\), and
\begin{equation}
 \label{eq:kappaw}
 \BB(\Ss_w)=\ii\sqrt3\,\kappa(w),\qquad\BB(S'_w)=2\kappa(w),\qquad\kappa(w)=\tfrac14\sum_e\kappa_{\ell(e)} .
\end{equation}
Hence
\begin{equation}
 \label{eq:pairkappa}
 \Ez[U_+(v)U_-(w)]=2\,\E[\omega_v\,\kappa(w)]\qquad(v\ne w).
\end{equation}

\subsection{The average over one bond}

Let \(p,q\) be the primal and \(d,f\) the dual faces at \(w\). We use the following planar facts. Almost surely all clusters are finite. Let \(P\) be an open and \(D\) a dual cluster. If a loop runs between \(P\) and \(D\), then there is exactly one, because \(D\) lies in one component of the complement of \(P\), and exactly one loop follows \(P\) in this component. The inner bank of this loop is \(D\) if \(D\) lies in a bounded component of the complement of \(P\), and otherwise it is \(P\).

By planar duality exactly one of the following holds: \(p\) and \(q\) are joined by open bonds other than \(w\) (this is \(J_w\)), or \(d\) and \(f\) are joined by dual bonds other than that of \(w\).

Assume \(J_w\), and let \(w\) be closed. Then \(p,q\) belong to one open cluster \(P\) and \(d,f\) to one dual cluster \(D\), joined at least by the dual bond \(w\). Both strands of the tile run between \(P\) and \(D\), so they belong to one loop, which passes \(w\) twice. So \(\kappa(w)=k_w\). Now let \(w\) be open, all other bonds being the same. The bond \(w\) closes a circuit with an open path from \(p\) to \(q\), and this circuit separates \(d\) from \(f\). So \(d\) and \(f\) belong to different dual clusters \(D_d,D_f\), and each of them has one loop with the open cluster \(P\cup\{w\}\), which carries two of the four sides of \(w\). If \(k_w=1\), then \(D\) lies in a bounded component of the complement of \(P\). So \(D_d\) and \(D_f\) lie in bounded components of the complement of \(P\cup\{w\}\), and \(\kappa(w)=1\). If \(k_w=-1\), then \(D\) lies in the unbounded component of the complement of \(P\). The bond \(w\) cuts this component into a bounded and an unbounded part, and \(d,f\) lie in different parts. So one of the two loops has \(\kappa=1\), the other \(\kappa=-1\), and \(\kappa(w)=0\). The average of \(\kappa(w)\) over the two states of \(w\) is \(1\) if \(k_w=1\) and \(-\frac12\) if \(k_w=-1\). This is \(\frac34k_w+\frac14\).

Off \(J_w\) exchange the colours. This changes the signs of all \(\kappa_\ell\) and of \(k_w\), and the average is \(\frac34k_w-\frac14\). In particular the single loop appears for exactly one state of \(w\), closed on \(J_w\) and open off \(J_w\), and in all cases the average is
\begin{equation}
 \label{eq:kappabar}
 \bar\kappa_w=\tfrac34\,k_w+\tfrac12\,\one_{J_w}-\tfrac14 .
\end{equation}

\subsection{Monotonicity and the end of the proof}

\(\one_{J_w}\) is nondecreasing in the bonds other than \(w\). For \(k_w\) we show:

\smallskip
\noindent\emph{Claim.} \(k_w=1\) if and only if there is a simple circuit of open bonds other than \(w\) that surrounds \(d\) and is contained in the cluster of \(p\) or of \(q\), the clusters being formed without \(w\).

\smallskip
Let \(P_p,P_q\) be these two clusters. On \(J_w\) they are equal, the single loop appears when \(w\) is closed, and \(k_w=1\) if and only if \(d\) lies in a bounded component of the complement of \(P_p\). This is equivalent to the existence of a circuit in \(P_p\) around \(d\). Off \(J_w\) the single loop appears when \(w\) is open, and \(k_w=1\) if and only if \(P_p\cup P_q\cup\{w\}\) contains a circuit around \(d\). A simple circuit does not use \(w\), because \(p\) and \(q\) are not joined without \(w\). So it lies in \(P_p\) or in \(P_q\). This proves the claim.

If a circuit as in the claim exists and a bond \(v\ne w\) is opened, then the circuit remains, and the cluster that contains it can only grow. So \(k_w\) is nondecreasing.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let \(f\) be a nondecreasing function of the bonds other than \(w\) with values in \(\{a,b\}\), \(a<b\), and let \(v\ne w\). Averaging over the state of \(v\) gives \(\E[\omega_vf]=\frac12(b-a)\,\PP(v\text{ is pivotal for }f)\). The bond \(w\) is independent of \(\omega_v\) and of all other bonds. So \eqref{eq:pairkappa} and \eqref{eq:kappabar} give
\[
 \Ez[U_+(v)U_-(w)]=2\,\E[\omega_v\bar\kappa_w]=\tfrac32\,\E[\omega_vk_w]+\E[\omega_v\one_{J_w}]
 =\tfrac32\,\PP(v\text{ piv. for }k_w)+\tfrac12\,\PP(v\text{ piv. for }J_w). \qedhere
\]
\end{proof}

\begin{lemma}
\label{lem:pairsize}
There are \(c,C>0\) with \(c\,\pi_2(1,x)\pi_4(1,x)\le\Ez[U_+(v)U_-(w)]\le C\,\pi_2(1,x)\pi_4(1,x)\) for all \(v\ne w\), \(x=|v-w|_\infty\).
\end{lemma}

\begin{proof}
The upper bound is a case of Lemma~\ref{lem:raw} below, whose proof does not use the present lemma. For the lower bound it is enough by Theorem~\ref{thm:A} to show \(\PP(v\text{ is pivotal for }k_w)\ge c\,\pi_2(1,x)\pi_4(1,x)\).

Let \(x\) be large, \(B_w=B(w,\lfloor x/8\rfloor)\) and \(B_v=B(v,\lfloor x/8\rfloor)\). Consider the following event for the bonds other than \(v\) and \(w\). In \(B_w\) an open arm joins \(p\) or \(q\) to \(\partial B_w\), and a dual arm joins \(d\) or \(f\) to \(\partial B_w\). In \(B_v\) two open arms start at the two primal corners of \(v\) and two dual arms at the two dual corners of \(v\), and they reach \(\partial B_v\). Outside \(B_v\cup B_w\) and within distance \(8x\) of \(v\): a dual path joins the two dual arms of \(v\) and goes around \(B_w\); a dual path joins the dual arm of \(w\) to this path; an open path joins the open arm of \(w\) to the open arm of \(v\) on the inner side of the dual path; and an open path joins the other open arm of \(v\) to an open circuit that surrounds \(B(v,4x)\). By (F3) the arms in \(B_v\) and \(B_w\) can be required to end in prescribed intervals. Then the paths outside can be found in disjoint corridors made of a bounded number of rectangles of size comparable to \(x\). By (F1), (F2) and independence the event has probability at least \(c\,\pi_2(1,x)\pi_4(1,x)\).

On this event let \(v\) be closed. Then there is a dual circuit through \(v\) around \(w\), and it is joined to \(d\) or \(f\) by a dual path that does not use \(w\). The clusters of \(p\) and \(q\) without \(w\) lie inside this dual circuit. An open circuit in one of them that surrounds \(d\) also surrounds \(f\), since it does not use \(w\), and it would cross the dual path. So \(k_w=-1\) by the claim. Let \(v\) be open. Then the cluster of \(p\) or \(q\) contains the large open circuit, and \(k_w=1\). So \(v\) is pivotal.

For bounded \(x\) it is enough to give one configuration of finitely many bonds for each \(v\). Let \(r,s\) be the ends of \(v\). In the primal lattice without \(w\) choose disjoint simple paths, one from \(\{p,q\}\) to one end of \(v\) and one from the other end to a large circuit around \(v\) and \(w\), such that neither path uses \(v\) and the second one avoids \(p\) and \(q\). Let the bonds of the two paths and of the circuit be open and all other bonds inside the circuit closed. If \(v\) is closed, the cluster of \(p\) and that of \(q\) contain no circuit around \(d\), and if \(v\) is open one of them does.
\end{proof}

\section{The two-arm bound}
\label{sec:twoarm}

\begin{proposition}
\label{prop:twoarm}
For every \(\varepsilon>0\) there is \(C_\varepsilon\) with \(\pi_2(r,R)\le C_\varepsilon(r/R)^{1/4-\varepsilon}\) for \(1\le r\le R\).
\end{proposition}

This is contained in \cite[Lemma 5.5]{OA-NOM}. The following derivation uses Theorem~\ref{thm:SLE} for one square only.

\paragraph{The lattice square.} Colour the faces so that the primal faces are the points \(x\in\Z^2\) with \(x_1+x_2\) even, in coordinates that are shifted by a half unit with respect to the vertices. They form a square lattice with nearest-neighbour steps \((\pm1,\pm1)\). For \(N\ge1\) let \(\Gamma_N\) be the closed polygon in this lattice that starts at \((-N,-N)\) and visits
\begin{gather*}
 (-N,-N),\,(-N+1,-N-1),\,(-N+2,-N),\,\dots,\,(N,-N),\\
 (N+1,-N+1),\,(N,-N+2),\,\dots,\,(N,N),
\end{gather*}
and then runs in the same way along the top and the left side back to \((-N,-N)\). On each side it alternates between the line of the side of the square \([-N,N]^2\) and the parallel line at distance one outside. It is a simple closed nearest-neighbour polygon. So its bounded interior \(D_N\), scaled by \(1/N\), is a lattice domain in the sense of \cite[Section 1.1]{OA-FK}, at mesh \(\sqrt2/N\) and rotated by \(45^\circ\). Let \(D=(-1,1)^2\), \(a=(-1,-1)\) and \(b=(1,1)\). Let \(\beta\) run through \(\partial D\) counterclockwise with constant speed, \(\beta(0)=a\), \(\beta(\frac12)=b\), and let \(\beta_N(t)\) be the point of \(N^{-1}\Gamma_N\) that is projected to \(\beta(t)\) orthogonally to the side of \(D\). Then \(\beta_N\) is injective on \([0,1)\), \(\beta_N(0)=a\), \(\beta_N(\frac12)=b\), and \(|\beta_N-\beta|\le1/N\). This is the approximation required in \cite[(1.3)]{OA-FK}.

\paragraph{The interface.} The free arc is the part of \(\Gamma_N\) counterclockwise from \((-N,-N)\) to \((N,N)\), the bottom and the right side. The wired arc is the rest, the left and the top side. The bonds of the wired arc are declared open. All other bonds in the closure of \(D_N\) are independent and open with probability \(\frac12\), since at \(q=1\) the wiring does not change the law. The dual faces just outside the free arc are joined to each other and form the dual arc. There is a unique strand \(\eta_N\) from \((-N,-N)\) to \((N,N)\) that has the cluster of the wired arc on one side and the dual cluster of the dual arc on the other. In the drawing with quarter circles in the tiles it is a simple curve, and this drawing differs from the one in \cite{OA-FK} by at most a constant times the mesh. By Theorem~\ref{thm:SLE}, \(N^{-1}\eta_N\) converges in law to chordal \(\mathrm{SLE}_6\) from \(a\) to \(b\) in \(D\), for the distance \cite[(1.4)]{OA-FK}, the uniform distance up to reparametrization.

\begin{proof}[Proof of Proposition~\ref{prop:twoarm}]
\emph{Step 1: arms force a visit.} Let \(w\) be a vertex at distance at most one from the centre of \(D_N\). There are absolute constants \(C,r_1\) with
\begin{equation}
 \label{eq:visit}
 \pi_2(r,N)\le C\,\PP(\eta_N\text{ meets }B(w,r))\qquad(r_1\le r\le N/8).
\end{equation}
By (F3), with probability at least \(c\,\pi_2(r,N)\) there are an open and a dual arm from \(B(w,r)\) to \(\partial B(w,\lfloor N/2\rfloor)\) that end near the middle of the left and of the right side of this box. By (F1) and (F2) they can be continued, in two disjoint horizontal corridors of width comparable to \(N\), the open one to the left side of \(\Gamma_N\) and the dual one to the right side. This costs a constant factor. Assume that this happens and that \(\eta_N\) does not meet \(B(w,r)\). The curve \(\eta_N\) cuts \(D_N\) into two sides, one next to the wired arc and one next to the dual arc, and \(B(w,r)\) lies on one of them. But the open path joins \(B(w,r)\) to the wired arc, the dual path joins it to the dual arc, and none of them crosses \(\eta_N\). This is a contradiction, and \eqref{eq:visit} follows.

\emph{Step 2: a fixed ratio.} Let \(\Lambda\ge16\) be an integer, \(N=\Lambda r\), \(r\to\infty\). For large \(r\) the box \(N^{-1}B(w,r)\), relative to the centre of \(D_N\), is contained in the closed disc \(\overline{\mathsf D}(0,2/\Lambda)\). The set of curves that meet this disc is closed for the uniform distance. By weak convergence
\[
 \limsup_{r\to\infty}\PP(\eta_{\Lambda r}\text{ meets }B(w,r))\le\PP\bigl(\mathrm{SLE}_6\text{ in }(D;a,b)\text{ meets }\overline{\mathsf D}(0,2/\Lambda)\bigr).
\]
Let \(\varphi\) be a conformal map of \(D\) onto the upper half plane with \(\varphi(a)=0\) and \(\varphi(b)=\infty\). Let \(\mathsf r\) be the reflection in the diagonal through \(a\) and \(b\). Then \(-\overline{\varphi\circ\mathsf r}\) is another map of this kind, so it equals \(\lambda\varphi\) with \(\lambda>0\), and \(\lambda=1\) since \(\mathsf r\) is an involution. So \(\varphi\) maps the diagonal to the imaginary half axis, and after scaling \(\varphi(0)=\ii\). For large \(\Lambda\), \(\varphi(\overline{\mathsf D}(0,2/\Lambda))\) is contained in the disc of radius \(C/\Lambda\) around \(\ii\). By \cite[Proposition 4]{Bef} chordal \(\mathrm{SLE}_\kappa\) in the half plane visits the disc of radius \(\epsilon\) around \(\ii\) with probability at most \(C\epsilon^{1-\kappa/8}\), and \(1-\frac68=\frac14\). With \eqref{eq:visit},
\[
 \limsup_{r\to\infty}\pi_2(r,\Lambda r)\le C_1\Lambda^{-1/4}
\]
with \(C_1\) independent of \(\Lambda\).

\emph{Step 3: many scales.} We may assume \(\varepsilon<\frac14\). Choose \(\Lambda\) with \(2C_1\le\Lambda^\varepsilon\), and then \(r_0\) with \(\pi_2(r,\Lambda r)\le\Lambda^{-1/4+\varepsilon}\) for \(r\ge r_0\). By the first inequality in \eqref{eq:quasi}, \(\pi_2(r,\Lambda^nr)\le\Lambda^{-(1/4-\varepsilon)n}\) for \(r\ge r_0\). For \(\Lambda^nr\le R<\Lambda^{n+1}r\) this gives \(\pi_2(r,R)\le\Lambda^{1/4}(r/R)^{1/4-\varepsilon}\). If \(1\le r<r_0\le R\), then \(\pi_2(r,R)\le\pi_2(r_0,R)\le\Lambda^{1/4}r_0^{1/4}(r/R)^{1/4-\varepsilon}\). If \(R<r_0\) the ratio \(r/R\) is bounded below.
\end{proof}

\section{Smeared charges}
\label{sec:smeared}

\subsection{Densities and patches}

\(\mathsf D(x,r)\) is the Euclidean disc. Fix a smooth radial probability density \(b\) with support in \(\mathsf D(0,\frac1{100})\), and let \(b_x^T(y)=T^{-2}b((y-x)/T)\). For a face centre \(x\) and \(T\ge T_0\) the \emph{patch} of \((x,T)\) is the set of tiles contained in \(\mathsf D(x,T/10)\). A loop is \emph{in} a patch if all its tiles are. For \(0<u\le\frac\pi{12}\) let
\[
 L_\pm^u(T)=\E\,\Pi_\pm^u(x,T),\qquad\Pi_\pm^u(x,T)=\prod_{\ell\text{ in the patch of }(x,T)}\cw\bigl(\pm u\,b_x^T(\Int\ell)\bigr).
\]
All weights in this product lie between \(\cw(\frac\pi{12})>\frac12\) and \(\cw(-\frac\pi{12})<2\). By translation invariance \(L_\pm^u(T)\) does not depend on \(x\). Loops in a patch have weight one unless they meet or surround \(\mathsf D(x,T/100)\).

We need a simple way to count the other loops. Let \(x_1,\dots,x_k\) have mutual distances at least \(T/4\), and let \(\mathsf E\) be a bounded set with \(\mathsf E\cap\mathsf D(x_i,T/20)=\emptyset\) for all \(i\). Put \(\sigma=\lfloor T/2000\rfloor\) and cover \(\mathsf E\) by boxes \(B(y,\sigma)\), \(y\in Y\), whose centres are at distance at most one from \(\mathsf E\). If \(\mathsf E\subset B(z,q)\) with \(q\ge T\) we can take \(|Y|\le C(q/T)^2\). Let
\begin{equation}
 \label{eq:VE}
 V_{\mathsf E}=\sum_{y\in Y}\Nst(y,\sigma).
\end{equation}
A loop of diameter at least \(T/25\) that meets \(\mathsf E\) meets some \(B(y,\sigma)\) and leaves \(B(y,2\sigma)\). So the number of these loops is at most \(V_{\mathsf E}\). The function \(V_{\mathsf E}\) depends only on tiles at distance at most \(T/200\) from \(\mathsf E\), and
\begin{equation}
 \label{eq:VEgood}
 \dist\bigl(y,\mathsf D(x_i,\tfrac T{100})\bigr)\ge\tfrac T{25}-2\ge32\sigma\qquad(y\in Y).
\end{equation}

\subsection{The field \texorpdfstring{\(D_\pm^t(w)\)}{D}}

Let \(w\) be a vertex and \(t\ge t_*\), a large absolute constant. Let \(x_1,x_2,x_3\) be face centres nearest to \(w+\frac t2\ee^{\ii\pi(j-1)/6}\), \(j=1,2,3\), chosen by a rule for \(x_j-w\) that does not depend on \(w\), and let \(x_4,\dots,x_{12}\) be their images under the quarter turns about \(w\). Put
\[
 \rho_w^t=\frac1{12}\sum_{i=1}^{12}b_{x_i}^t,\qquad D_\pm^t(w)=\exp\bigl(\pm\ii\pi(h(\rho_w^t)-h(p_w))\bigr),
\]
where \(h(\rho)=\int h\rho\) and \(p_w\) is a primal face at \(w\). Since \(h(p_w)\) is even, \(D_\pm^t(w)=\ee^{\pm\ii\pi h(\rho_w^t)}\). The density \(\rho_w^t\) is invariant under the quarter turns about \(w\). The centres \(x_i\) have mutual distances at least \(t/4\), since \(\sin\frac\pi{12}>\frac14\). So the patches of \((x_i,t)\) are disjoint. Let
\[
 \Pi_\pm=\prod_{i=1}^{12}\Pi_\pm^{\pi/12}(x_i,t),\qquad M_\pm(t)=\E\,\Pi_\pm=L_\pm^{\pi/12}(t)^{12}.
\]
For a loop \(\ell\) in one of these patches the corresponding factor is \(\cw(\pm\pi\rho_w^t(\Int\ell))\). By \eqref{eq:Bexp} the weight of any loop in \(\BB(D_\pm^t(w))\) has modulus \(|\cw(\pm\pi\rho_w^t(\Int\ell))|\), because the term \(h(p_w)\) changes the charge by \(0\) or \(\mp\pi\). A loop is \emph{relevant} if \(0<\rho_w^t(\Int\ell)<1\). The other loops have weight \(\pm1\).

\begin{lemma}
\label{lem:relevant}
There is a function \(V\) of the tiles in \(B(w,2t)\) that bounds the number of relevant loops that are not in one of the \(12\) patches, and \(\E[\Pi_\pm\Lambda^V]\le C_\Lambda M_\pm(t)\) for every \(\Lambda\ge1\).
\end{lemma}

\begin{proof}
Let \(V=V_{\mathsf E}\) with \(T=t\) and \(\mathsf E=B(w,t)\setminus\bigcup_i\mathsf D(x_i,t/20)\). Let \(\ell\) be relevant and not in a patch. Then \(\ell\) meets \(B(w,t)\), since otherwise it surrounds the whole support of \(\rho_w^t\) or no part of it. It meets or surrounds a disc \(\mathsf D(x_i,t/100)\) and has a point at distance at least \(t/10-2\) from \(x_i\). So its diameter is at least \(t/25\). If it did not meet \(\mathsf E\), it would be contained in one disc \(\mathsf D(x_j,t/20)\), hence in a patch. So \(\ell\) is counted by \(V\). For the moments apply Lemma~\ref{lem:charged} to \(W=\Pi_\pm\) with the discs \(\mathsf D(x_i,t/100)\) and \(m_0=\frac12\), then \eqref{eq:VEgood}, Lemma~\ref{lem:tilt}(a) and Hölder's inequality.
\end{proof}

\subsection{Comparison of charges}
\label{ssec:compare}

We now use the Gaussian limit to compare the numbers \(L_\pm^u\) at two scales. Fix an integer \(n\ge2\) and let
\[
 u=\frac\pi{6n},\qquad m\in\{4n,\,5n-1\},\qquad m_0=2\sin\frac\pi{6n} .
\]
Let \(0<t\le\tau\le\frac1{200n}\), \(T=tR\ge T_0\) and \(T'=\tau R\), and let \(K\ge2\). Place the following charges, where each centre is rounded to a nearest face centre.

\begin{itemize}
\item Group \(0\): \(m\) charges \(-u\) at scale \(T\) with centres \(iTe_2\), \(0\le i<m\).
\item Group \(1\): \(m-4n\) charges \(+u\) at scale \(T'\) with centres \(KRe_1+iT'e_2\), \(0\le i<m-4n\). It is empty if \(m=4n\).
\item Groups \(j=2,\dots,4n+1\): one charge \(+u\) at scale \(T'\) with centre \(K^jRe_1\).
\end{itemize}

Let \(G=\sum_iu_ib_{x_i}^{T_i}\) be the sum of these densities, \(u_i=\pm u\) and \(T_i\in\{T,T'\}\). The total charge is zero, and the patches are disjoint. The discs \(\mathsf D(x_i,T_i/100)\) are called the charged discs. Let
\[
 W=\prod_\ell\cw(G(\Int\ell)),\qquad W^+=\prod_\ell w^+(\ell),\qquad w^+(\ell)=\max\bigl(|\cw(G(\Int\ell))|,m_0\bigr)\in[m_0,2].
\]
By \eqref{eq:Bexp} and \eqref{eq:identity}, \(\E\,W=\Ez\exp(\ii\int hG)\). By the choice of \(m_0\),
\begin{equation}
 \label{eq:positive}
 \cw(\alpha)\ge m_0\ \text{ for }\ -\tfrac{5\pi}6+\tfrac\pi{6n}\le\alpha\le\tfrac\pi6-\tfrac\pi{6n},\qquad \cw(\alpha)\ge1\ \text{ for }-\tfrac{2\pi}3\le\alpha\le0,
\end{equation}
because \(\cw(\alpha)=2\cos(\alpha+\frac\pi3)\) is concave where it is positive.

\begin{lemma}
\label{lem:compare}
For each \(n\) one can choose \(K\) such that the following holds for all \(t,\tau,R\) as above, with constants \(c,C>0\) that depend on \(n\) and \(\tau\).
\begin{itemize}
\item[(i)] \(\frac12\E\,W^+\le\E\,W\le\E\,W^+\).
\item[(ii)] If \(m=4n\), then \(c\,(L_-^u(T)L_+^u(T'))^{4n}\le\E\,W^+\le C(L_-^u(T)L_+^u(T'))^{4n}\).
\item[(iii)] If \(m=5n-1\), then \(\E\,W^+\ge c\,(L_-^u(T)L_+^u(T'))^{5n-1}\,\PP(Q)\), where \(Q\) is the event that an open path joins \(B(0,2mT)\) to \(\partial B(0,R)\).
\end{itemize}
\end{lemma}

\begin{proof}
\emph{Step 1: signs.} For \(1\le j\le4n\) let \(q'_j=K^{j+1/3}R\) and \(q''_j=K^{j+2/3}R\). For large \(K\) the patches of the groups \(0,\dots,j\) lie in \(B(0,q'_j/100)\), and those of the other groups lie outside \(B(0,10q''_j)\). Let \(\mathrm{bad}_j\) be the event that no loop in \(A(0;q'_j,q''_j)\) surrounds \(0\). Assume that no \(\mathrm{bad}_j\) occurs, and let \(\ell_j\) be a loop in \(A(0;q'_j,q''_j)\) that surrounds \(0\). Let \(\ell\) be a loop that meets or surrounds a charged disc, and let \(i\) be the largest index of a group for which this is so.

Suppose that \(i\ge2\) and that \(\ell\) also meets or surrounds a disc of a group \(j<i\). This disc lies inside \(\ell_{i-1}\) and the one of group \(i\) outside. So \(\ell\) is not contained in the interior of \(\ell_{i-1}\), and its interior is not disjoint from it. As loops are disjoint, \(\ell\) surrounds \(\ell_{i-1}\). So there are three cases. In the first \(\ell\) meets or surrounds discs of group \(i\) only. In the second \(i\ge2\) and \(\ell\) surrounds all charges of the groups \(0,\dots,i-1\). In the third \(i=1\) and \(\ell\) touches discs of the groups \(0\) and \(1\). The charge of the groups \(0,\dots,i-1\) with \(i\ge2\) is \(-(4n+2-i)u\). So in all cases
\[
 -mu\le G(\Int\ell)\le\max(u,(m-4n)u).
\]
Since \(m\le5n-1\) and \(n\ge2\), this interval is contained in the first interval in \eqref{eq:positive}, and \(\cw(G(\Int\ell))\ge m_0\). Hence \(W=W^+\) if no \(\mathrm{bad}_j\) occurs. In general \(|W|\le W^+\), so
\begin{equation}
 \label{eq:signs}
 \E\,W\ge\E\,W^+-2\sum_{j=1}^{4n}\E[W^+;\mathrm{bad}_j].
\end{equation}

\emph{Step 2: the bad events are rare for the tilted law.} Fix \(j\) and write \(q'=q'_j\), \(q''=q''_j\). Let \(W_{\rm in}\) be the product of \(w^+(\ell)\) over the loops in \(B(0,q')\), and \(W_{\rm out}\) the product over the loops that do not meet \(B(0,q'')\). Cover \(\partial B(0,q')\) by an absolute number of boxes \(B(y,\sigma_1)\), \(\sigma_1=\lceil q'/1000\rceil\), with centres on it, and let \(V_1\) be the sum of the \(\Nst(y,\sigma_1)\). A loop with \(w^+(\ell)\ne1\) that meets \(\partial B(0,q')\) also meets or surrounds a charged disc in \(B(0,q'/100)\) or outside \(B(0,10q')\). So its diameter is at least \(q'/2\), and \(V_1\) bounds the number of these loops. Define \(V_2\) in the same way for \(\partial B(0,q'')\). A loop with \(w^+(\ell)\ne1\) that is not considered so far is contained in \(A(0;q',q'')\) and surrounds \(0\), since the annulus contains no charge. Its charge is \(-(4n+1-j)u\in[-\frac{2\pi}3,0]\), and its weight is at least one by \eqref{eq:positive}. There is no such loop on \(\mathrm{bad}_j\). Therefore
\[
 W^+\ge W_{\rm in}W_{\rm out}\,m_0^{V_1+V_2},\qquad W^+\one_{\mathrm{bad}_j}\le W_{\rm in}W_{\rm out}\,2^{V_1+V_2}\one_{\mathrm{bad}'_j},
\]
where \(\mathrm{bad}'_j\supset\mathrm{bad}_j\) is the event that no loop in \(A(0;2q',\frac12q'')\) surrounds \(0\). The pair \((W_{\rm in},V_1)\) depends on tiles in \(B(0,2q')\) only, the pair \((W_{\rm out},V_2)\) on tiles outside \(B(0,\frac12q'')\). So these pairs and \(\mathrm{bad}'_j\) are independent. The points \(y\) have distance at least \(32\sigma_1\) from all charged discs. By Lemma~\ref{lem:charged} with \(A=2/m_0\) and Lemma~\ref{lem:tilt}(a), all exponential moments of \(V_1\) under the law with density \(W_{\rm in}/\E\,W_{\rm in}\) are bounded by constants that depend on \(n\) only, and similarly for \(V_2\) and \(W_{\rm out}\). By this and Jensen's inequality,
\[
 \E\,W^+\ge c_n\,\E\,W_{\rm in}\,\E\,W_{\rm out},\qquad\E[W^+;\mathrm{bad}_j]\le C_n\,\E\,W_{\rm in}\,\E\,W_{\rm out}\,\PP(\mathrm{bad}'_j).
\]
By \eqref{eq:circuit}, \(\PP(\mathrm{bad}'_j)\le C(4q'/q'')^c=C'K^{-c/3}\). The constants do not depend on \(K\). So for \(K\) large, depending on \(n\), the sum in \eqref{eq:signs} is at most \(\frac14\E\,W^+\). This proves (i). From now on \(K\) is fixed.

\emph{Step 3: loops outside the patches.} Let \(\Pi\) be the product of \(w^+(\ell)\) over the loops in the patches. These factors are the ones in the definition of \(L_\pm^u\), and by independence \(\E\,\Pi=(L_-^u(T)L_+^u(T'))^m\). Put \(q_0=2mT\le R/20\) and \(q_1=2K^{4n+1}R\),
\[
 \mathsf E_0=B(0,q_0)\setminus\bigcup_{\text{group }0}\mathsf D(x_i,\tfrac T{20}),\qquad
 \mathsf E_1=B(0,q_1)\setminus\Bigl(B(0,\tfrac R2)\cup\bigcup_{\text{groups}\ge1}\mathsf D(x_i,\tfrac{T'}{20})\Bigr),
\]
and let \(V_0=V_{\mathsf E_0}\) at scale \(T\) and \(V_\infty=V_{\mathsf E_1}\) at scale \(T'\), as in \eqref{eq:VE}. We claim that a loop \(\ell\) with \(w^+(\ell)\ne1\) that is not in a patch is counted by \(V_0\) or \(V_\infty\), or else satisfies
\begin{equation}
 \label{eq:exceptional}
 \ell\subset B(0,\tfrac R2),\quad\ell\text{ surrounds }B(0,q_0),\quad G(\Int\ell)=-mu .
\end{equation}

Note that \(\ell\) does not surround all charges. Assume first that \(\ell\) meets or surrounds a charged disc with centre \(x_i\) of a group \(\ge1\). Its diameter is at least \(T'/25\), as in the proof of Lemma~\ref{lem:relevant}. If \(\ell\) is not contained in \(B(0,q_1)\), then it meets \(B(0,q_1)\), since it does not surround all charges, so it meets \(\mathsf E_1\) near \(\partial B(0,q_1)\). If \(\ell\subset B(0,q_1)\) and \(\ell\) does not meet \(\mathsf E_1\), then it is contained in \(B(0,\frac R2)\) or in one of the discs \(\mathsf D(x_{i'},T'/20)\). The first is impossible because the disc of \(x_i\) lies outside \(B(0,\frac R2)\), and the second because \(\ell\) is not in a patch. So \(V_\infty\) counts \(\ell\). Assume now that \(\ell\) meets or surrounds charged discs of group \(0\) only. If \(\ell\) meets \(\mathsf E_0\), then \(V_0\) counts it. Otherwise \(\ell\) does not meet \(B(0,q_0)\), since it is not in a patch, and it surrounds \(B(0,q_0)\). So \(G(\Int\ell)=-mu\). If \(\ell\) is not contained in \(B(0,\frac R2)\), then it meets \(\mathsf E_1\), as before, and it is counted by \(V_\infty\). This proves the claim.

Apply Lemma~\ref{lem:charged} to \(\Pi\) with all charged discs. By \eqref{eq:VEgood}, and since the two scales are separated by the region between \(B(0,q_0)\) and \(B(0,\frac R2)\), Lemma~\ref{lem:tilt}(a) gives \(\widetilde\E\,\Lambda^{V_0+V_\infty}\le C_{\Lambda,n,\tau}\) for the law \(\widetilde\PP\) with density \(\Pi/\E\,\Pi\). The number of terms in \(V_\infty\) depends on \(K\), \(n\) and \(\tau\) only.

\emph{Step 4: conclusion.} Let \(m=4n\). Then \(mu=\frac{2\pi}3\) and \(\cw(-mu)=1\), so the loops in \eqref{eq:exceptional} have \(w^+(\ell)=1\). Hence \(\Pi\,m_0^{V_0+V_\infty}\le W^+\le\Pi\,2^{V_0+V_\infty}\), and (ii) follows from Step 3 and Jensen's inequality.

Let \(m=5n-1\). On \(Q\) no loop as in \eqref{eq:exceptional} exists, since it would cross an open path. So \(W^+\ge\Pi\,m_0^{V_0+V_\infty}\) on \(Q\). Let \(Q'\supset Q\) be the event that an open path in \(A(0;2q_0,\frac R4)\) crosses this annulus. The patches contain no tile of \(A(0;q_0,R)\). So \(\widetilde\PP(Q)=\PP(Q)\), and under \(\widetilde\PP\) the event \(Q'\) is independent of \(V_0\) and \(V_\infty\). By (F1) and (F2), \(\PP(Q')\le C\PP(Q)\). Hence \(\widetilde\E[V_0+V_\infty\mid Q]\le C\,\widetilde\E[V_0+V_\infty]\le C_{n,\tau}\), and by Jensen's inequality for the law \(\widetilde\PP(\,\cdot\mid Q)\)
\[
 \E\,W^+\ge\E\,\Pi\;\PP(Q)\;m_0^{\widetilde\E[V_0+V_\infty\mid Q]}\ge c\,\E\,\Pi\;\PP(Q). \qedhere
\]
\end{proof}

\begin{proposition}
\label{prop:exponents}
Let \(\sigma^2\) be the number in Theorem~\ref{thm:GFF}.
\begin{itemize}
\item[(i)] There are absolute constants \(c,C>0\) such that for \(0<t\le\tau\le1\) and \(R\ge R_0(t,\tau)\)
\begin{equation}
 \label{eq:MM}
 c\,(t/\tau)^{\pi\sigma^2/6}\le M_-(tR)\,M_+(\tau R)\le C(t/\tau)^{\pi\sigma^2/6}.
\end{equation}
\item[(ii)] For \(n\ge2\), \(s_n=\frac{5n-1}{4n}\), \(0<t\le\frac1{200n}\) and \(R\ge R_0(n,t)\), the probability that an open path joins \(B(0,10ntR)\) to \(\partial B(0,R)\) is at most \(C_n\,t^{\frac{\pi\sigma^2}9(s_n^2-s_n)}\).
\end{itemize}
The function \(R_0\) can be chosen bounded on compact sets of \(t\) and \(\tau\).
\end{proposition}

\begin{proof}
Take \(\tau_n=\frac1{200n}\) and \(0<t\le\tau_n\) in Lemma~\ref{lem:compare}. In macroscopic units \(G\) is a density \(g_R\) with \(\Ez\exp(\ii\int hG)=\Ez\,\ee^{\ii h_R(g_R)}\). It converges uniformly, as \(R\to\infty\), to a smooth density \(g^t\) with the centres not rounded. By Lemma~\ref{lem:tests}(ii), \(\E\,W\to\exp(-\frac12K_\sigma(g^t,g^t))\), and the same is true if \(t\) is replaced by a sequence that converges to \(t\). So the convergence is uniform on compact sets of \(t\in(0,\tau_n]\). In
\[
 -\tfrac12K_\sigma(g^t,g^t)=\frac{\sigma^2}{4\pi}\sum_{i,j}u_iu_j\iint\log|z-z'|\,b^{t_i}_{x_i}(z)\,b^{t_j}_{x_j}(z')\,\dd z\,\dd z'
\]
the pairs in group \(0\) contribute \(m^2u^2\log t+O_n(1)\) to the sum, and all others \(O_n(1)\). So for \(R\ge R_0(n,t)\)
\[
 c_n\,t^{\sigma^2m^2u^2/(4\pi)}\le\E\,W\le C_n\,t^{\sigma^2m^2u^2/(4\pi)} .
\]
Let \(m=4n\). Then \(mu=\frac{2\pi}3\), and Lemma~\ref{lem:compare}(i),(ii) gives
\begin{equation}
 \label{eq:LL}
 c_n\,t^{\pi\sigma^2/9}\le\bigl(L_-^u(tR)\,L_+^u(\tau_nR)\bigr)^{4n}\le C_n\,t^{\pi\sigma^2/9}.
\end{equation}
For \(n=2\) we have \(u=\frac\pi{12}\), and the power \(\frac{12}8\) of \eqref{eq:LL} is \eqref{eq:MM} for \(\tau=\tau_2\). For other \(\tau\) replace \(R\) by \(\tau R/\tau_2\) and \(t\) by \(\tau_2t/\tau\).

Let \(m=5n-1\). Then \(mu=\frac{2\pi}3s_n\). Lemma~\ref{lem:compare}(i),(iii) and \eqref{eq:LL} give
\[
 c_n\,t^{\frac{\pi\sigma^2}9s_n}\,\PP(Q)\le2\,\E\,W\le C_n\,t^{\frac{\pi\sigma^2}9s_n^2},
\]
with \(Q\) as in the lemma. If the box \(B(0,2mtR)\) is replaced by \(B(0,10ntR)\), the probability grows at most by a constant factor, by (F1) and (F2).
\end{proof}

\section{Words and their size}
\label{sec:responses}

\subsection{Letters}

The \emph{letters} are \(\omega_v\), \(S'_w\) and \(D_\pm^t(w)\), \(t\ge t_*\). A letter \(X\) has a centre \(w_X\) (\(v\) or \(w\)), a scale \(t_X\) (\(1\) for \(\omega_v\) and \(S'_w\), \(t\) for \(D_\pm^t(w)\)), and a \emph{target} \(\mathcal T_X\), the tile \(w_X\) in the first two cases and \(B(w,2t)\) in the third. For a word of letters with disjoint targets let
\[
 \langle X_1\cdots X_k\rangle=\E\Bigl[\prod_{i:X_i=\omega_{v_i}}\omega_{v_i}\;\BB\Bigl(\prod_{i:X_i\ne\omega_{v_i}}X_i\Bigr)\Bigr].
\]
By Proposition~\ref{prop:identity} this is \(\Ez[\prod_iX_i]\) with \(U_+(v)\) in place of \(\omega_v\). In particular \(\langle\,\cdots\omega_w\cdots\rangle+\langle\,\cdots S'_w\cdots\rangle\) is the expectation with \(U_-(w)\) at \(w\).

The \emph{size} of \(X\) is \(M_X=1\) for \(\omega_v,S'_w\) and \(M_X=M_\pm(t)\) for \(D_\pm^t(w)\). Its \emph{cost} at radius \(r\) is
\[
 \cost_\omega(r)=\pi_4(1,r),\qquad\cost_X(r)=M_X\,\pi_2(t_X,r)\quad(X=S'_w,\,D_\pm^t(w)).
\]

\begin{lemma}[Raw bound]
\label{lem:raw}
Let the boxes \(B_i=B(w_{X_i},R_i)\) be disjoint and \(\mathcal T_{X_i}\subset B_i\). Then
\[
 |\langle X_1\cdots X_k\rangle|\le C^k\prod_{i=1}^k\cost_{X_i}(R_i).
\]
The same bound holds if \(\prod_iX_i\) is multiplied by a function \(F_0\) of the arrows on \(j\) edges outside the boxes, with an additional factor \(2^j\sup|F_0|\).
\end{lemma}

The rest of this section proves the lemma, computes the first order of a single letter, and proves Proposition~\ref{prop:variance}.

\subsection{Exploration of a box}
\label{ssec:explore}

Let \(X\) be a letter and \(B(w,R_0)\supset\mathcal T_X\) a box, where \(w\) is a vertex with \(|w-w_X|_\infty\le t\) for some number \(t\ge t_X\). In most cases \(w=w_X\) and \(t=t_X\). Let \(K_1\ge16\) be a constant. Reveal the tiles of the box from the boundary inwards in dyadic steps: after step \(k\ge1\) the tiles in \(A(w;r_k,R_0)\), \(r_k=\lfloor2^{-k}R_0\rfloor\), are known. \emph{Stop} at the first \(r=r_k\ge K_1t\) such that at most two strands cross \(A(w;r,R_0)\). If there is no such \(r_k\), \emph{give up} and reveal the whole box.

If the exploration stops at \(r=r_k\) with \(k\ge2\), then at least four strands cross \(A(w;r_{k-1},R_0)\). So
\begin{equation}
 \label{eq:stop}
 \PP(\text{stop at }r)\le C\pi_4(r,R_0),\qquad\PP(\text{give up})\le C\pi_4(t,R_0).
\end{equation}
The event to give up depends only on tiles outside \(B(w,\frac12K_1t)\), if \(R_0\ge2K_1t\). If \(R_0<2K_1t\) we may give up at once, and the second bound still holds.

Suppose that the exploration stops at \(r\). The tiles in \(B(w,r)\) are independent of the revealed ones. The strands of \(A(w;r,R_0)\) that end on \(\partial B(w,r)\) either have both ends there or are crossing strands, and there are zero or two of the latter. Whatever the tiles in \(B(w,r)\) are, their arcs join these ends in pairs. So every strand with both ends on \(\partial B(w,r)\) becomes a part of a loop contained in \(B(w,R_0)\) or of the connection between the two crossing strands, and the two crossing strands are always joined to each other. We say that the loop through the two crossing strands is \emph{transmitted}. The loops that are not contained in \(B(w,R_0)\) are therefore determined by the revealed tiles and the tiles outside \(B(w,R_0)\), except for the course of the transmitted loop inside the box.

This course is irrelevant for other letters. Let \(\ell\) be the transmitted loop. A change of its course inside the box is a homotopy with fixed ends in the simply connected set \(B(w,R_0)\). So the position of a point outside the box, inside or outside of \(\ell\), does not change. For the same reason \(\kappa_\ell\) does not depend on the tiles in \(B(w,r)\): a tile of \(\ell\) outside the box has a bank of each colour, and whether the bank lies inside \(\ell\) is not changed. The loops contained in the box do not surround any point outside of it and give a factor one if no letter is affected by them.

Let \(Y=\kappa_\ell\xi_\ell\) for the transmitted loop \(\ell\). This is the height of its dual bank minus the height of its primal bank. Sum over the orientations of the loops contained in \(B(w,R_0)\), with their weights, and average over the tiles in \(B(w,r)\). For \(X\ne\omega_v\) this turns \(X\) into a function of \(Y=\pm1\), or a number if there is no transmitted loop. We write it as
\[
 \operatorname{resp}(X)=\mathfrak A+\mathfrak BY,\qquad|\operatorname{resp}(X)|:=|\mathfrak A|+|\mathfrak B|,
\]
with \(\mathfrak B=0\) if there is no transmitted loop. We call it the \emph{response} of \(X\). It is a function of the revealed tiles. If \(X=\omega_v\), its average is zero, and nothing outside depends on it. We put \(\operatorname{resp}(\omega_v)=0\).

\begin{lemma}[Zero mean]
\label{lem:zeromean}
Let \(X=S'_w\) or \(X=D_\pm^t(w)\), \(\mathcal T_X\subset B(w_X,r')\subset B(w,r)\), and let \(E_{r'}\) be the event that an arc of \(B(w_X,r')\) visits \(\mathcal T_X\). The part of \(\operatorname{resp}(X)\) from the complement of \(E_{r'}\) is zero.
\end{lemma}

\begin{proof}
A loop that does not visit \(\mathcal T_X\) gives a factor one: for \(S'_w\) this is clear, and for \(D_\pm^t(w)\) it surrounds the whole support of \(\rho_w^t\) together with \(p_w\), or no part of it. On the complement of \(E_{r'}\) all loops that visit \(\mathcal T_X\) are contained in \(B(w_X,r')\). So \(\BB(X)\) is a function \(\Phi\) of the tiles in \(B(w_X,r')\). A quarter turn about \(w_X\) preserves the event and the law of these tiles, and it changes the sign of \(\Phi\). For \(S'_w\) we have \(\Phi=2\kappa(w)\) by \eqref{eq:kappaw}, and the quarter turn exchanges the colours. For \(D_\pm^t(w)\) the density \(\rho_w^t\) is invariant, and \(p_w\) is replaced by a dual face \(d\) at \(w\). Since \(h(d)-h(p_w)\) is odd, this gives a factor \(-1\) for every orientation of the loops. So the average of \(\Phi\) is zero.
\end{proof}

By the lemma with the largest possible \(r'\), and since \(B(w_X,r-t)\subset B(w,r)\), only configurations in which two strands cross from the target to distance \(r-t\) contribute to the response. For \(X=D_\pm^t(w)\), the modulus of the orientation sum over loops in the box is at most \(\Pi_\pm2^V\), with \(V\) as in Lemma~\ref{lem:relevant}, for both values of \(Y\). The function \(\Pi_\pm2^V\) depends on the target only and is independent of a crossing of \(A(w_X;2t_X,r-t)\). For \(X=S'_w\) the orientation sum is bounded by a constant. So
\begin{equation}
 \label{eq:respbound}
 |\operatorname{resp}(X)|\le CM_X\,\pi_2(t_X,r)\qquad(r\ge K_1t).
\end{equation}

\begin{proof}[Proof of Lemma~\ref{lem:raw}]
Explore all boxes, with \(w=w_{X_i}\) and \(t=t_{X_i}\). The boxes are independent. Let \(\mathcal F\) be generated by all revealed tiles and the tiles outside the boxes. The conditional expectation of \(\prod\omega_{v_i}\BB(\prod X_i)\) given \(\mathcal F\) is the sum over the orientations of the remaining loops of the product of the responses \(\mathfrak A_i+\mathfrak B_iY_i\) of the stopped boxes, of the letters in the boxes that gave up, and of the weights of these loops. It is multilinear in the responses. A loop has a factor of modulus at most \(2\). We count the loops for which the factor is not one or \(\pm1\): at most one for each stopped box, at most two for each \(S'_w\) in a box that gave up, and the relevant loops for each \(D_\pm^t(w)\) in a box that gave up. The factors of the relevant loops in a patch are the ones in \(\Pi_\pm\), and the number of the others is at most \(V\). So the conditional expectation is at most
\[
 \prod_{\text{stopped}}2|\operatorname{resp}(X_i)|\prod_{\text{gave up},\,\omega}1\prod_{\text{gave up},\,S'}C\prod_{\text{gave up},\,D}\Pi_\pm2^V .
\]
A function \(F_0\) of the arrows on \(j\) edges outside the boxes gives at most \(j\) more loops with a factor at most \(2\). This product is a product of functions of the tiles in the single boxes. So it is enough to bound the expectation for each box. For \(\omega_v\) it is at most \(C\pi_4(1,R_i)\) by \eqref{eq:stop}. For the other letters it is, by \eqref{eq:stop}, \eqref{eq:respbound}, Lemma~\ref{lem:relevant} and independence, at most
\[
 CM_X\Bigl(\sum_r\pi_4(r,R_i)\,\pi_2(t_X,r)+\pi_4(t_X,R_i)\Bigr)\le CM_X\,\pi_2(t_X,R_i)\sum_r(r/R_i)^{\varepsilon_0},
\]
where \(r\) runs over the numbers \(\lfloor2^{-k}R_i\rfloor\). Here we used \eqref{eq:four} and \eqref{eq:quasi}. The last sum is bounded.
\end{proof}

\subsection{One marked arc}
\label{ssec:onearc}

Let \(X=S'_w\) or \(X=D_\pm^t(w)\). Let \(B\supset\mathcal T_X\) be a box, and suppose that exactly one arc \(\gamma\) of \(B\) visits \(\mathcal T_X\). Let \(Y_\gamma=\pm1\) be the height of the dual bank of \(\gamma\) minus the height of its primal bank. Sum over the orientations of the loops contained in \(B\).

\emph{The letter \(D_\pm^t(w)\).} Take heights relative to the primal bank of \(\gamma\), which has an even height. The other arcs do not visit \(\mathcal T_X\), and a loop in \(B\) does not surround \(\gamma\). So the height of a face in \(\mathcal T_X\) is \(Y_\gamma\) if it lies on the dual side of \(\gamma\), and \(0\) otherwise, plus the contributions of the loops in \(B\) around it. Let \(m\) be the \(\rho_w^t\)-mass of the dual side of \(\gamma\), and let \(\mathcal W=\prod\cw(\pm\pi\rho_w^t(\Int\ell))\) over the loops in \(B\) that visit \(\mathcal T_X\). Then \(D_\pm^t(w)\) becomes \(\mathcal W\,\ee^{\pm\ii\pi mY_\gamma}=\mathfrak a+\mathfrak b\,Y_\gamma\) with
\begin{equation}
 \label{eq:abD}
 \mathfrak a=\mathcal W\cos\pi m,\qquad\mathfrak b=\pm\ii\,\mathcal W\sin\pi m,\qquad|\mathfrak a|+|\mathfrak b|\le2\,\Pi_\pm2^V .
\end{equation}

\emph{The letter \(S'_w\).} If both strands of the tile \(w\) belong to \(\gamma\), then \(\Ss_w=Y_\gamma\). If one of them belongs to a loop \(\ell\) in \(B\), then \(\Ss_w=\frac12(Y_\gamma+\kappa_\ell\xi_\ell)\). Since \(\BB(\xi_\ell)=\ii\sqrt3\) and \(\eta\sqrt3=1\), \(S'_w\) becomes \(\mathfrak a+\mathfrak bY_\gamma\) with
\begin{equation}
 \label{eq:abS}
 (\mathfrak a,\mathfrak b)=(0,-2\ii\eta)\quad\text{or}\quad(\mathfrak a,\mathfrak b)=(\kappa_\ell,-\ii\eta).
\end{equation}

A quarter turn about \(w\) exchanges the colours and the two banks. So \(m\) becomes \(1-m\), \(\mathcal W\) does not change, and \(\kappa_\ell\) changes sign. Hence
\begin{equation}
 \label{eq:turn}
 \mathfrak a\mapsto-\mathfrak a,\qquad\mathfrak b\mapsto\mathfrak b\qquad\text{under a quarter turn about }w.
\end{equation}
In the same way \(\mathfrak b\) is invariant under every translation by a vector of \(\Z^2\), even or odd, if the letter is moved along: an odd translation exchanges the colours, and \(\sin\pi(1-m)=\sin\pi m\). The numbers \(\mathfrak b\) are in \(\ii\R\).

\subsection{The variance}
\label{ssec:variance}

\begin{proof}[Proof of Proposition~\ref{prop:variance}]
\emph{Lower bound.} Fix an absolute constant \(\tau\le\frac1{16}\) and let \(0<t\le\tau\). Let \(w=0\) and \(v=w_{4R}\) be a vertex at distance \(4R\) on the horizontal axis. By Lemma~\ref{lem:tests},
\[
 \langle D_+^{\tau R}(v)\,D_-^{tR}(w)\rangle\longrightarrow\exp\bigl(-\tfrac12K_\sigma(g,g)\bigr),\qquad g=\pi(\rho^\tau_{4e_1}-\rho^t_0),
\]
where \(\rho_z^t\) is now the density with centres at \(z+\frac t2\ee^{\ii\pi k/6}\). The integral over pairs of points near \(0\) gives \(-\frac12K_\sigma(g,g)=\frac{\pi\sigma^2}4\log t+O_\tau(1)\), so the limit is at least \(c_\tau t^{\pi\sigma^2/4}\). By Lemma~\ref{lem:raw} with boxes of radius \(R\), \eqref{eq:MM} and Proposition~\ref{prop:twoarm} the left side is for large \(R\) at most
\[
 CM_+(\tau R)\,M_-(tR)\,\pi_2(tR,R)\le C_{\tau,\varepsilon}\,t^{\pi\sigma^2/6}\,t^{1/4-\varepsilon} .
\]
Let \(t\downarrow0\). Then \(\frac{\pi\sigma^2}4\ge\frac{\pi\sigma^2}6+\frac14-\varepsilon\) for every \(\varepsilon>0\), and \(\sigma^2\ge3/\pi\).

\emph{Upper bound.} Let \(n\ge2\) and \(x_n=\frac{\pi\sigma^2}9(s_n^2-s_n)\), \(s_n=\frac{5n-1}{4n}\). By Proposition~\ref{prop:exponents}(ii) there is \(C_n\) such that for every small \(t'>0\) and \(R\ge R_0(n,t')\) the probability of an open path between \(B(0,t'R)\) and \(\partial B(0,R)\) is at most \(C_nt'^{\,x_n}\). An open path from \(0\) to distance \(R\) crosses the annuli \(A(0;t'^{\,k+1}R/2,t'^{\,k}R/2)\), \(k\ge0\), and these are independent. So the probability of such a path is at most \((C_n't'^{\,x_n})^{k_R-C(t')}\) with \(k_R=\lfloor\log R/\log(1/t')\rfloor\). By Theorem~\ref{thm:onearm}, \(\frac5{48}\ge x_n-\log C'_n/\log(1/t')\). Let \(t'\downarrow0\) and then \(n\to\infty\). Since \(s_n\to\frac54\),
\[
 \frac5{48}\ge\frac{\pi\sigma^2}9\cdot\frac54\cdot\frac14=\frac{5\pi\sigma^2}{144},\qquad\text{that is}\qquad\sigma^2\le\frac3\pi. \qedhere
\]
\end{proof}

From now on \(\sigma^2=3/\pi\) and \(K_\sigma=K\). With \eqref{eq:MM}, for \(0<t\le\tau\le1\) and \(R\ge R_0(t,\tau)\),
\begin{equation}
 \label{eq:half}
 M_-(tR)\,M_+(\tau R)\le C\,(t/\tau)^{1/2}.
\end{equation}

\section{Forgetting the start of an arc}
\label{sec:forget}

Far away from its target, a letter \(S'_w\) or \(D_\pm^t(w)\) acts through one arc, with the coefficient \(\mathfrak b\) of Section~\ref{ssec:onearc}. In this section we show that the law of the continuation of the arc does not depend on the letter, up to an error that is a power of the ratio of scales. So the influence of the letter is given by one number.

That arms forget their start, with an error that is a power of the ratio of scales, is known. The proof by repeated trials is the one of \cite[Proposition 3.1]{GPS} for four arms, and \cite[Proposition 6.2]{OA-NOM} couples different starts of two arms through an annulus with exactly two crossing strands, for \(1\le q<4\). We need a version with the signed coefficients \(\mathfrak b\) and with letters at different scales.

\subsection{Setting}
\label{ssec:setting}

Fix a vertex \(w\), \(t\ge1\) and \(r\ge K_1t\), where \(K_1\) is a large absolute constant that will be increased several times. Let \(X\) be a letter \(S'_{w_X}\) or \(D_\pm^{t_X}(w_X)\) with \(|w_X-w|_\infty\le t\) and \(t_X\le t\). So \(\mathcal T_X\subset B(w,3t)\). Put \(l_0=\lceil t^{3/4}r^{1/4}\rceil\). Let \(\mathcal U_X\) be the event that exactly one arc of \(B(w,l_0)\) visits \(\mathcal T_X\). This arc is called \(\gamma\), and \(\mathfrak b_X\) is its coefficient \(\mathfrak b\) for \(B=B(w,l_0)\).

For an arc \(\gamma\) of a box \(B(w,l)\) let \(e(\gamma)\) be the smallest integer \(l'\) such that the loop of \(\gamma\) is contained in \(B(w,l')\). For \(l'\ge l\) we say that \(\gamma\) \emph{reaches} \(l'\), and write \(\gamma\to l'\), if \(l'<e(\gamma)\). Then the maximal piece of the loop in \(B(w,l')\) that contains \(\gamma\) is an arc of \(B(w,l')\), which we call the continuation of \(\gamma\) in \(B(w,l')\).

On \(\mathcal U_X\) the coefficient \(\mathfrak b\) of the continuation in a larger box is the same \(\mathfrak b_X\). Indeed no other arc of \(B(w,l_0)\) visits the target, so the pieces of loops in the target and the loops to which they belong are the same for the larger box.

\subsection{Extension of an arc}

\begin{lemma}[Extension]
\label{lem:extension}
There is an absolute constant \(K_3\) such that the following holds. For every \(\vartheta\in(0,1)\) there are \(c_\vartheta>0\) and \(l_\vartheta\), and for every \(l\ge1\) there is a function \(q_l\in[0,1]\) of the tiles in \(A(w;16l,16K_3l)\), with these properties.
\begin{itemize}
\item[(a)] Let \(l\ge l_\vartheta\), and let \(\zeta\) be a configuration of the tiles in \(B(w,l)\) with an arc \(\gamma\) such that \(\PP(\gamma\to12l\mid\zeta)\ge\vartheta\). Let \(G_l\) be the event that exactly two strands cross \(A(w;16l,16K_3l)\) and that both belong to the continuation of \(\gamma\) in \(B(w,16K_3l)\). Let \(\xi\) be the configuration in \(A(w;16l,16K_3l)\). Then \(\PP(G_l\mid\zeta,\xi)\ge c_\vartheta\,q_l(\xi)\).
\item[(b)] For \(\varrho\ge32K_3l\) let \(\mathcal V_\varrho\) be the event that exactly two strands cross \(A(w;16l,16K_3l)\) and that these two strands, if they are joined to each other by the tiles of \(B(w,16l)\), do not belong to a loop contained in \(B(w,\varrho)\). This event depends on the tiles outside \(B(w,16l)\) only, and \(\E[q_l\one_{\mathcal V_\varrho}]\ge c\,\pi_2(l,\varrho)\) with \(c>0\) absolute.
\end{itemize}
\end{lemma}

\begin{proof}
\emph{Step 1: exit points.} Let \(\Diamond\) be the set of tiles \(v\) with \(|v-w|_1\le10l\). Its boundary follows four lines parallel to the bonds, up to distance one, and \(B(w,l)\subset\Diamond\subset B(w,10l)\). Given \(\zeta\), follow the loop of \(\gamma\) from each of the two ends of \(\gamma\) outwards until it leaves \(\Diamond\) for the first time. If \(\gamma\to12l\) this gives two disjoint strands \(\lambda,\lambda'\) in \(\Diamond\), which end at points \(e,e'\in\partial\Diamond\). Let \(0<\delta\le\frac18\delta_1\) and \(\delta_1<1\). We call \((\lambda,\lambda')\) \emph{good} if \(e\) has distance at least \(\delta_1l\) from the corners of \(\Diamond\), and if exactly one strand contained in \(\lambda\cup\lambda'\) crosses the half annulus \(\{\delta l\le|x-e|\le\frac14\delta_1l\}\cap\Diamond\).

We claim that for \(\delta_1\) and then \(\delta\) small, depending on \(\vartheta\), the probability that \(\lambda,\lambda'\) exist and are not good is at most \(\frac12\vartheta\). If \(e\) is close to a corner, then a bank of \(\lambda\) joins the disc of radius \(2\delta_1l\) around the corner to distance \(l\). By \eqref{eq:onearm} this has probability at most \(C\delta_1^c\). If two or more strands cross the half annulus at \(e\), then between them and on both sides of them there are at least three arms of alternating colours in the half annulus. Choose at most \(C/\delta\) points on \(\partial\Diamond\) with spacing \(\delta l\). By (F4) for the half annuli of radii \(2\delta l\) and \(\frac18\delta_1l\) around these points, the probability is at most \(C\delta^{-1}(\delta/\delta_1)^2\). All tiles used here lie outside \(B(w,l)\) and are independent of \(\zeta\). This proves the claim. So \((\lambda,\lambda')\) exists and is good with conditional probability at least \(\frac12\vartheta\), given \(\zeta\).

\emph{Step 2: leaving \(\Diamond\).} Fix a good pair \((\lambda,\lambda')\). The tiles outside \(B(w,l)\) that are not visited by \(\lambda\) or \(\lambda'\) are still independent and fair. In particular this holds for all tiles outside \(\Diamond\). Let \(\mathsf M=\mathsf D(e,\frac14\delta_1l)\), and let \(\phi\) be the polar angle around \(e\), with \(0<\phi<\pi\) outside \(\Diamond\), up to the error of size one in the position of \(\partial\Diamond\). Let \(\lambda^*\) be the last piece of \(\lambda\), from its last visit to \(\partial\mathsf M\) to \(e\). Since the pair is good, no other part of \(\lambda\cup\lambda'\) meets the disc \(\mathsf D(e,\delta l)\). Let \(\rho_+\) and \(\rho_-\) be the rays \(\phi=\frac{2\pi}3\) and \(\phi=\frac\pi3\) from \(e\) to \(\partial\mathsf M\), changed at bounded distance from \(e\) so that they stay outside \(\Diamond\) and meet only at \(e\). The curves \(\lambda^*\), \(\rho_+\) and \(\rho_-\) meet only at \(e\), and they cut \(\mathsf M\) into three Jordan domains. Let \(O_+\) be the one between \(\rho_+\) and \(\lambda^*\), and \(O_-\) the one between \(\lambda^*\) and \(\rho_-\). They lie on different sides of \(\lambda^*\). Assume that \(O_+\) is on the side of the open bank of \(\lambda^*\) and \(O_-\) on the side of the dual bank. The other case is a reflection.

Let \(\mathcal E_+\) be the event that some open path consists of unvisited bonds in \(O_+\), starts on the circle \(|x-e|=\delta l\) in the sector \(\frac{3\pi}4\le\phi\le\frac{5\pi}6\), and ends at a vertex of the open bank of \(\lambda^*\). Let \(\mathcal E_-\) be the same event for dual paths, with \(O_-\), the sector \(\frac\pi6\le\phi\le\frac\pi4\) and the dual bank. We claim that each of the two events has probability at least an absolute constant \(c_1>0\), if \(l\) is large depending on \(\vartheta\). The two bonds of a tile cross at its centre, and \(O_+\cap O_-=\emptyset\). So the two events depend on disjoint sets of unvisited tiles, and they are independent.

By symmetry it is enough to consider \(\mathcal E_+\). Let \(\widetilde\omega\) be the configuration that agrees with \(\omega\) on the unvisited tiles and is resampled, independently and fairly, on the visited ones. Given \(\lambda\) and \(\lambda'\), \(\widetilde\omega\) is critical percolation in \(\mathsf M\). Put \(a=\frac12\delta l\). By (F1) and (F2), with probability at least \(c_1\) the configuration \(\widetilde\omega\) contains a simple open circuit \(\mathcal C\) in \(\{\frac a2\le|x-e|\le a\}\) around \(e\), and an open path \(\mathsf R\) in the sector \(\frac{3\pi}4\le\phi\le\frac{5\pi}6\) that joins the circles \(|x-e|=\frac a2\) and \(|x-e|=2a\). We show that \(\mathcal E_+\) occurs in this case. The boundary of \(O_+\) consists of \(\rho_+\), \(\lambda^*\) and an arc of \(\partial\mathsf M\), and \(\mathcal C\) separates \(e\) from this arc. So \(\mathcal C\) contains an arc \(\sigma\) that joins \(\rho_+\) to \(\lambda^*\) and lies in \(O_+\) except for its ends. Near \(\rho_+\) no tile is visited, and \(\sigma\) can reach \(\lambda^*\) only along a bond in a visited tile. Follow \(\sigma\) from \(\rho_+\) to the first bond that lies in a visited tile, and let \(x\) be the last vertex before this bond and \(\sigma'\) the part of \(\sigma\) up to \(x\). All bonds of \(\sigma'\) are unvisited, so they are open in \(\omega\), and \(x\in O_+\) is a corner of a tile \(T\) that is visited by \(\lambda^*\).

The vertex \(x\) belongs to the open bank of \(\lambda^*\). If \(T\) is open in \(\omega\), then both primal corners of \(T\) belong to the open bank of every strand in \(T\). Let \(T\) be closed. Each of its strands cuts off one primal corner, and this corner belongs to its open bank. If \(x\) were not cut off by a strand of \(\lambda^*\), then \(x\) could be joined inside \(T\), without crossing \(\lambda^*\), to the dual side of the strand of \(\lambda^*\) in \(T\). As \(T\) does not meet \(\rho_+\), \(x\) would not lie in \(O_+\), a contradiction.

The tile \(T\) meets \(\Diamond\). Outside \(\Diamond\) the domain \(O_+\) is the sector \(\frac{2\pi}3<\phi<\pi\) of \(\mathsf M\). So \(\sigma'\) runs in \(O_+\cap\{\frac a2\le|x-e|\le a\}\) from the ray \(\rho_+\) to a point at bounded distance from \(\Diamond\), and it crosses the sector \(\frac{3\pi}4\le\phi\le\frac{5\pi}6\) between its two straight sides. So it has a vertex in common with \(\mathsf R\). Follow \(\mathsf R\) from the circle \(|x-e|=\delta l\) to its first vertex on \(\sigma'\), and then \(\sigma'\) to \(x\). The tiles in the sector are unvisited, and \(\sigma'\) meets \(\rho_+\) only at its start. So this is a path as in the definition of \(\mathcal E_+\). This proves the claim.

\emph{Step 3: corridors.} Let \(T_1=w+[12l,16l]\times[-l,l]\) and \(Z_1=w+[12l,13l]\times[-l,l]\), and let \(T_2,Z_2\) be their images under the reflection \(x_1-w_1\mapsto w_1-x_1\). The set \(B(w,12l)\setminus\Diamond\) is an annulus of width at least \(l\). So there are two disjoint curves in it, one from the sector of \(\mathcal E_+\) at \(e\) to the left side of \(Z_1\) and one from the sector of \(\mathcal E_-\) to the right side of \(Z_2\). They may wind around \(\Diamond\). They can be thickened to disjoint corridors that are covered by a number \(C_\vartheta\) of rectangles of size at least \(c_\vartheta l\). Inside \(\mathsf M\) the first corridor stays in \(O_+\setminus\Diamond\) and the second in \(O_-\setminus\Diamond\). So the first corridor and \(O_+\) are disjoint from the second corridor and \(O_-\). The first corridor begins with an annular region in \(O_+\setminus\Diamond\) around the arc \(\{|x-e|=\delta l,\ \frac{3\pi}4\le\phi\le\frac{5\pi}6\}\), at distance at least \(c\,\delta l\) from \(\Diamond\) and from \(\rho_+\). An open circuit in this region meets the path of \(\mathcal E_+\), which starts on the arc and ends at bounded distance from \(\Diamond\). The second corridor begins in the same way. By (F1) and (F2), with probability at least \(c'_\vartheta\) the open path of Step 2 is continued through the first corridor and through \(Z_1\) to the right side of \(Z_1\), and the dual path is continued through the second corridor and through \(Z_2\) to the left side of \(Z_2\).

\emph{Step 4: the function \(q_l\).} Let \(f_1(\xi)\) be the conditional probability, given \(\xi\), that there is an open path in \(Z_1\) from the bottom to the top of \(Z_1\) that is joined to \(\partial B(w,16K_3l)\) by an open path in \(T_1\cup A(w;16l,16K_3l)\). Let \(f_2(\xi)\) be the same probability for dual paths in \(Z_2\) and \(T_2\cup A(w;16l,16K_3l)\). Let
\[
 q_l(\xi)=f_1(\xi)\,f_2(\xi)\,\one_{\{\text{exactly two strands cross }A(w;16l,16K_3l)\}} .
\]
Given \(\zeta\), a good pair and \(\xi\), the events for open paths in Steps 2--4 are increasing and use tiles of one set, and the events for dual paths are decreasing and use tiles of a disjoint set. By (F2) all of them occur together with probability at least \(c_\vartheta''f_1(\xi)f_2(\xi)\). Assume that they occur and that exactly two strands cross \(A(w;16l,16K_3l)\). The open path through \(Z_1\) from left to right meets the one from the bottom to the top. So the open bank of the loop of \(\gamma\) is joined to \(\partial B(w,16K_3l)\) by an open path in this box, and in the same way for the dual bank. If the loop of \(\gamma\) were contained in the box, one of its banks would lie inside the loop and could not be joined to \(\partial B(w,16K_3l)\). So \(\gamma\to16K_3l\), and the continuation of \(\gamma\) contains two crossing strands. These are the only ones, and \(G_l\) occurs. This proves (a).

\emph{Step 5: proof of (b).} Let \(\mathcal H\) be the event that an open path crosses \(Z_1\) from the bottom to the top and is joined to \(\partial B(w,\varrho)\) by an open path in \(T_1\cup A(w;16l,\varrho)\), and that the same holds for dual paths with \(Z_2,T_2\). By (F1)--(F3), \(\PP(\mathcal H)\ge c_2\pi_2(16l,\varrho)\) with \(c_2\) absolute. On \(\mathcal H\) at least two strands cross \(A(w;16l,16K_3l)\) and at least two cross \(A(w;16K_3l,\varrho)\). By independence, \eqref{eq:four} and \eqref{eq:quasi}, the probability of \(\mathcal H\) together with four strands that cross the first annulus is at most
\[
 \pi_4(16l,16K_3l)\,\pi_2(16K_3l,\varrho)\le CK_3^{-\varepsilon_0}\pi_2(16l,\varrho).
\]
Choose \(K_3\) such that this is at most \(\frac12c_2\pi_2(16l,\varrho)\). Suppose that \(\mathcal H\) occurs and exactly two strands cross the first annulus. If they are joined by the tiles of \(B(w,16l)\), then the open and the dual bank of the resulting strand are both joined to \(\partial B(w,\varrho)\), so the strand is not part of a loop contained in \(B(w,\varrho)\). Hence \(\mathcal V_\varrho\) occurs. The events that define \(f_1\) and \(f_2\) also occur. Condition on the tiles outside \(B(w,16l)\). It follows that \(\E[q_l\one_{\mathcal V_\varrho}]\ge\frac12c_2\pi_2(16l,\varrho)\), and \(\pi_2(16l,\varrho)\ge\pi_2(l,\varrho)\).
\end{proof}

\subsection{Coupling}

Let \(\Phi\) be a function, with values in \(\C\) or \(\C^2\), of an arc \(\gamma\) of \(B(w,l_0)\) and of all tiles, with the following properties.
\begin{itemize}
\item[(\(\Phi\)1)] \(|\Phi|\le1\), and \(\Phi=0\) unless \(\gamma\to r/4\).
\item[(\(\Phi\)2)] Let \(l_0\le l'\le l''\le r/4\), and suppose that exactly two strands cross \(A(w;l',l'')\) and that they belong to the continuation of \(\gamma\). Then \(\Phi\) is a function of the tiles outside \(B(w,l')\) only. This function does not depend on \(\gamma\) or on \(X\).
\end{itemize}
The tiles outside \(B(w,r)\) may be fixed. The reference is the letter \(X_0=S'_w\). For it
\begin{equation}
 \label{eq:reference}
 \PP(\mathcal U_{X_0},\,\gamma\to r/2)\ge c\,\pi_2(1,r).
\end{equation}
To see this, let an open path join a primal corner of the tile \(w\) to \(\partial B(w,r/2)\) and a dual path a dual corner. By (F3) this has probability at least \(c\,\pi_2(1,r)\). These corners are joined by a side of the tile, and the loop through this side has both its banks joined to \(\partial B(w,r/2)\). So it is not contained in \(B(w,r/2)\), and an arc of \(B(w,l_0)\) visits the tile \(w\) and reaches \(r/2\). If two arcs of \(B(w,l_0)\) visit the tile, then four strands cross \(A(w;1,l_0)\). By \eqref{eq:four} and \eqref{eq:quasi} this and \(\gamma\to r/2\) have together probability at most \(Cl_0^{-\varepsilon_0}\pi_2(1,r)\), and \(l_0\ge K_1^{1/4}\) is large.

\begin{lemma}[Forgetting the start]
\label{lem:forget}
There are absolute constants \(C,\beta>0\) such that for every \(\Phi\) with \((\Phi1)\) and \((\Phi2)\) and every letter \(X\) as in Section~\ref{ssec:setting}
\[
 \Bigl|\E[\mathfrak b_X\Phi;\mathcal U_X]-\overline\Phi\;\E[\mathfrak b_X;\mathcal U_X,\,\gamma\to r/4]\Bigr|\le CM_X\,\pi_2(t_X,r)\,(t/r)^\beta,\qquad
 \overline\Phi=\frac{\E[\Phi;\mathcal U_{X_0}]}{\PP(\mathcal U_{X_0},\gamma\to r/4)} .
\]
The number \(\overline\Phi\) does not depend on \(X\).
\end{lemma}

\begin{proof}
\emph{Step 1: trials.} Let \(H=32K_3\) and \(l_i=H^il_0\) for \(0\le i<k\), where \(k\) is the largest integer with \(H^kl_0\le r/4\). Since \(l_0\le2t^{3/4}r^{1/4}\), \(k\ge c\log(r/t)\) for \(r\ge K_1t\). The \emph{state} \(\zeta_i\) consists of the tiles in \(B(w,l_i)\) and the continuation of \(\gamma\) in \(B(w,l_i)\), if \(\gamma\to l_i\). The trial \(i\) is \emph{bad} if \(\gamma\to l_i\) and \(\PP(\gamma\to12l_i\mid\zeta_i)<\vartheta\).

By \eqref{eq:abD}, \eqref{eq:abS} and Lemma~\ref{lem:relevant}, and since on \(\mathcal U_X\) two strands cross from the target to \(\partial B(w,l_0)\), \(\E[|\mathfrak b_X|;\mathcal U_X]\le CM_X\pi_2(t_X,l_0)\). For a set \(J\) of trials, successive conditioning gives
\[
 \E[|\mathfrak b_X|;\,\mathcal U_X,\,\text{all trials in }J\text{ are bad},\,\gamma\to r/4]\le CM_X\,\pi_2(t_X,l_0)\,\vartheta^{|J|}.
\]
There is an absolute \(C_1\) with \(\pi_2(l_0,r)\ge C_1^{-k-1}\), so \(\pi_2(t_X,l_0)\le CC_1^k\pi_2(t_X,r)\). Let \(\mathcal N\) be the event that more than \(k/3\) trials are bad. Summing over the at most \(2^k\) sets \(J\) with \(|J|\ge k/3\),
\begin{equation}
 \label{eq:manybad}
 \E[|\mathfrak b_X|;\,\mathcal U_X,\,\mathcal N,\,\gamma\to r/4]\le CM_X\,\pi_2(t_X,r)\,(2C_1\vartheta^{1/3})^k .
\end{equation}
Fix \(\vartheta\) with \(2C_1\vartheta^{1/3}\le\frac12\). Then the last factor is at most \(C(t/r)^\beta\). Let \(K_1\) be so large that \(l_0\ge l_\vartheta\).

\emph{Step 2: a common part.} Let \(\zeta\) be a state at \(l_i\), \(\gamma\to l_i\), for which the trial \(i\) is not bad. Condition on \(\zeta\) and on \(\gamma\to r/4\). Consider the configuration \(\xi\) in \(A_i=A(w;16l_i,16K_3l_i)\) on the event \(G_{l_i}\) of Lemma~\ref{lem:extension}. On \(G_{l_i}\) the event \(\gamma\to r/4\) coincides with \(\mathcal V_{r/4}\), which depends on the tiles outside \(B(w,16l_i)\). So the law of \(\xi\) on \(G_{l_i}\) under this conditioning is
\[
 \frac{\PP(\dd\xi)\,\PP(G_{l_i}\mid\zeta,\xi)\,\PP(\mathcal V_{r/4}\mid\xi)}{\PP(\gamma\to r/4\mid\zeta)}\ \ge\ \frac{c_\vartheta\,q_{l_i}(\xi)\,\PP(\mathcal V_{r/4}\mid\xi)\,\PP(\dd\xi)}{\pi_2(l_i,r/4)}\ \ge\ c_3\,\varkappa_i(\dd\xi),
\]
where \(\varkappa_i\) is the probability law with density proportional to \(q_{l_i}(\xi)\PP(\mathcal V_{r/4}\mid\xi)\) with respect to \(\PP(\dd\xi)\), and \(c_3>0\) is absolute, by part (b) of Lemma~\ref{lem:extension}. The law \(\varkappa_i\) does not depend on \(\zeta\). Given \(\xi\), \(G_{l_i}\) and \(\gamma\to r/4\), the tiles outside \(B(w,16K_3l_i)\) have the law \(\PP(\,\cdot\mid\xi,\mathcal V_{r/4})\), which does not depend on \(\zeta\) either.

\emph{Step 3: coupling.} For a state \(\zeta\) at \(l_0\) with \(\PP(\gamma\to r/4\mid\zeta)>0\) let \(\widehat\PP_\zeta=\PP(\,\cdot\mid\zeta,\gamma\to r/4)\), \(\widehat\Phi(\zeta)=\widehat\E_\zeta\Phi\) and \(\nu(\zeta)=\widehat\PP_\zeta(\mathcal N)\). Let \(\zeta,\zeta'\) be two such states. Run the laws \(\widehat\PP_\zeta\) and \(\widehat\PP_{\zeta'}\) from \(l_0\) outwards, independently until a trial \(i\) that is bad for neither of the two. At such a trial use the common part of Step 2: with probability \(c_3\) both configurations have the same \(\xi\) with law \(\varkappa_i\), \(G_{l_i}\) occurs for both, and we choose the same tiles outside \(B(w,16K_3l_i)\). With probability \(1-c_3\) sample \(\xi\) and the event \(G_{l_i}\) from the remaining parts of the two laws, and continue with the next trial. If the coupling succeeds at trial \(i\), then the two configurations agree outside \(B(w,16l_i)\), and by \((\Phi2)\) with \(l'=16l_i\) and \(l''=16K_3l_i\) the two values of \(\Phi\) agree. If \(\mathcal N\) occurs for none of the two configurations, there are at least \(k/3-1\) trials that are bad for neither. So
\[
 |\widehat\Phi(\zeta)-\widehat\Phi(\zeta')|\le2\bigl((1-c_3)^{k/3-1}+\nu(\zeta)+\nu(\zeta')\bigr).
\]

\emph{Step 4: conclusion.} The number \(\overline\Phi\) is the mean of \(\widehat\Phi(\zeta')\) for the law of the state \(\zeta'\) at \(l_0\) given \(\mathcal U_{X_0}\) and \(\gamma\to r/4\). The mean of \(\nu(\zeta')\) for this law is at most \(C(t/r)^\beta\), by \eqref{eq:manybad} for \(X_0\), \eqref{eq:reference} and \(|\mathfrak b_{X_0}|\ge\eta\). So \(|\widehat\Phi(\zeta)-\overline\Phi|\le C(t/r)^\beta+2\nu(\zeta)\) for every \(\zeta\). The coefficient \(\mathfrak b_X\) is a function of the state at \(l_0\). Hence the left side of the claim is at most
\begin{multline*}
 \E\bigl[|\mathfrak b_X|\,(C(t/r)^\beta+2\nu(\zeta_0));\,\mathcal U_X,\,\gamma\to r/4\bigr]\\
 \le C(t/r)^\beta\,\E[|\mathfrak b_X|;\,\mathcal U_X,\,\gamma\to r/4]+2\,\E[|\mathfrak b_X|;\,\mathcal U_X,\,\mathcal N,\,\gamma\to r/4].
\end{multline*}
The first expectation is at most \(CM_X\pi_2(t_X,r)\), and the second is bounded in \eqref{eq:manybad}.
\end{proof}

\subsection{The strength of a letter}

For \(X=S'_{w_X}\) or \(X=D_\pm^{t_X}(w_X)\) and an integer \(\varrho\) with \(\mathcal T_X\subset B(w_X,\varrho)\) let \(\mathcal U_X^\varrho\) be the event that exactly one arc of \(B(w_X,\varrho)\) visits \(\mathcal T_X\), and \(\mathfrak a_X^\varrho,\mathfrak b_X^\varrho\) its coefficients. The \emph{strength} of \(X\) at \(r\) is
\[
 \beta_X(r)=\text{average over the integers }\varrho\in[\tfrac r4,\tfrac r2]\text{ of }\E[\mathfrak b_X^\varrho;\mathcal U_X^\varrho].
\]
By the end of Section~\ref{ssec:onearc}, \(\beta_X(r)\in\ii\R\), and it does not change if the letter is translated by a vector of \(\Z^2\). So there are numbers \(\beta_{S'}(r)\) and \(\beta_{D_\pm^t}(r)\).

\begin{lemma}
\label{lem:strength}
Let \(w,t,r,X\) be as in Section~\ref{ssec:setting}. The constants \(C,c,\beta>0\) are absolute.
\begin{itemize}
\item[(i)] \(|\beta_X(r)|\le CM_X\pi_2(t_X,r)\) and \(|\beta_{S'}(r)|\ge c\,\pi_2(1,r)\).
\item[(ii)] Suppose that the exploration of \(B(w,R_0)\) in Section~\ref{ssec:explore} stops at \(r\). Then
\[
 \operatorname{resp}(X)=(\psi_0+\psi_1Y)\,\beta_X(r)+O\bigl(M_X\pi_2(t_X,r)(t/r)^\beta\bigr)
\]
with numbers \(|\psi_0|,|\psi_1|\le C\) that depend on the revealed tiles, on \(w\), \(t\) and \(r\), but not on \(X\).
\item[(iii)] For \(r'\ge r\), \(\beta_X(r')=\varpi\,\beta_X(r)+O\bigl(M_X\pi_2(t_X,r')(t/r)^\beta\bigr)\), with a number \(0\le\varpi\le C\pi_2(r,r')\) that depends on \(t,r,r'\) but not on \(X\).
\end{itemize}
\end{lemma}

\begin{proof}
\emph{Change of the box.} Let \(r'\ge r\) and let \(\theta_{r'}(\gamma)\) be the fraction of the integers \(\varrho\in[\frac{r'}4,\frac{r'}2]\) with \(\varrho<e(\gamma)\). We show
\begin{equation}
 \label{eq:changebox}
 \beta_X(r')=\E[\mathfrak b_X\,\theta_{r'}(\gamma);\mathcal U_X]+O\bigl(M_X\pi_2(t_X,r')(t/r)^\beta\bigr).
\end{equation}
Let \(\varrho\in[\frac{r'}4,\frac{r'}2]\). For large \(K_1\), \(B(w,l_0)\subset B(w_X,\varrho)\). On \(\mathcal U_X\) at most one arc of \(B(w_X,\varrho)\) visits \(\mathcal T_X\). It exists if and only if the loop of \(\gamma\) is not contained in \(B(w_X,\varrho)\), and then \(\mathfrak b_X^\varrho=\mathfrak b_X\). If \(\mathcal U_X^\varrho\) occurs but not \(\mathcal U_X\), then two arcs of \(B(w,l_0)\) visit \(\mathcal T_X\). Four strands cross from the target to \(\partial B(w,l_0)\) and two strands cross from there to distance \(\varrho-t\). Since \(|\mathfrak b_X^\varrho|\le2\Pi_\pm2^V\) or \(|\mathfrak b_X^\varrho|\le1\)\,, up to a constant, the contribution is at most
\[
 CM_X\,\pi_4(t_X,l_0)\,\pi_2(l_0,r')\le CM_X\,(t/l_0)^{\varepsilon_0}\,\pi_2(t_X,r')\le CM_X\,(t/r)^{\varepsilon_0/4}\pi_2(t_X,r').
\]
Finally, let \(e_X(\gamma)\) be defined like \(e(\gamma)\) with boxes centred at \(w_X\). Then \(|e_X(\gamma)-e(\gamma)|\le t\). So replacing \(e_X\) by \(e\) changes the fraction of the \(\varrho\) by at most \(Ct/r'\), and only if \(\gamma\) reaches \(r'/4-t\). This changes the expectation by at most \(CM_X\pi_2(t_X,r')\,t/r'\). This proves \eqref{eq:changebox}.

\emph{(i)} The upper bound is clear, since two strands cross from the target to distance \(r/4\). By \eqref{eq:abS}, \(\ii\,\mathfrak b_X^\varrho\ge\eta\) for \(X=S'_w\). So \(|\beta_{S'}(r)|\) is at least \(\eta\) times the smallest of the probabilities of \(\mathcal U_X^\varrho\), and the lower bound follows from \eqref{eq:reference}, applied with \(t=1\), and the bound for two arcs given above.

\emph{A consequence of Lemma~\ref{lem:forget}.} The function \(\theta_r\) satisfies \((\Phi1)\). It satisfies \((\Phi2)\), because in the situation of \((\Phi2)\) the number \(e(\gamma)>l''\) is determined by the two crossing strands and the tiles outside \(B(w,l')\). By \eqref{eq:reference}, \(\overline{\theta_r}\ge c\). So \eqref{eq:changebox} for \(r'=r\) and Lemma~\ref{lem:forget} give
\begin{equation}
 \label{eq:reach}
 \E[\mathfrak b_X;\mathcal U_X,\gamma\to r/4]=\overline{\theta_r}^{\,-1}\beta_X(r)+O\bigl(M_X\pi_2(t_X,r)(t/r)^\beta\bigr).
\end{equation}

\emph{(ii)} Fix the revealed tiles and an integer \(\varrho\in[\frac r4,\frac r2]\). By Lemma~\ref{lem:zeromean} with \(r'=\varrho\) only configurations in which an arc of \(B(w_X,\varrho)\) visits \(\mathcal T_X\) contribute to the response. If there are two such arcs, then four strands cross, and by \eqref{eq:four} the contribution is at most \(CM_X\pi_4(t_X,r)\le CM_X\pi_2(t_X,r)(t/r)^{\varepsilon_0}\). On \(\mathcal U_X^\varrho\) the letter becomes \(\mathfrak a_X^\varrho+\mathfrak b_X^\varrho Y_\gamma\) with the arc \(\gamma\) of \(B(w_X,\varrho)\). If the loop \(\ell\) of \(\gamma\) is contained in \(B(w,R_0)\), then the sum over its orientations replaces \(Y_\gamma=\kappa_\ell\xi_\ell\) by \(\ii\sqrt3\,\kappa_\ell\). Otherwise \(\ell\) is the transmitted loop and \(Y_\gamma=Y\). Let \(\Psi=\ii\sqrt3\kappa_\ell\) in the first case and \(\Psi=Y\) in the second, considered as a vector of the two coefficients of \(1\) and \(Y\). The expectation of \(\mathfrak a_X^\varrho\) on \(\mathcal U_X^\varrho\) is zero by \eqref{eq:turn}, because the quarter turn about \(w_X\) preserves \(\mathcal U_X^\varrho\) and the law of the tiles in \(B(w_X,\varrho)\). So
\[
 \operatorname{resp}(X)=\E[\mathfrak b_X^\varrho\Psi;\mathcal U_X^\varrho]+O\bigl(M_X\pi_2(t_X,r)(t/r)^{\varepsilon_0}\bigr).
\]
Average over \(\varrho\). As in the proof of \eqref{eq:changebox}, with the additional bounded factor \(\Psi\), this is \(\E[\mathfrak b_X\theta_r(\gamma)\Psi;\mathcal U_X]\) up to an error of the stated size. The function \(\Phi=\frac12\theta_r\Psi\) satisfies \((\Phi1)\) and \((\Phi2)\): if two strands of the continuation of \(\gamma\) are the only ones that cross \(A(w;l',l'')\), then the tiles outside \(B(w,l')\) determine whether the loop is transmitted, and otherwise they determine \(\kappa_\ell\). Lemma~\ref{lem:forget} and \eqref{eq:reach} give (ii).

\emph{(iii)} Let \(C_2\) be an absolute constant with \(\pi_2(r/4,r'/4)\le C_2\pi_2(r,r')\), and
\[
 \Phi=\frac1{C_2\pi_2(r,r')}\;\E\bigl[\theta_{r'}(\gamma)\bigm|\text{tiles in }B(w,r/4)\bigr].
\]
Since \(\gamma\to r'/4\) requires that two strands cross \(A(w;r/4,r'/4)\), \((\Phi1)\) holds, and \((\Phi2)\) holds as before. By Lemma~\ref{lem:forget}, \eqref{eq:changebox} and \eqref{eq:reach},
\[
 \beta_X(r')=C_2\pi_2(r,r')\,\overline\Phi\;\overline{\theta_r}^{\,-1}\beta_X(r)+O\bigl(\pi_2(r,r')M_X\pi_2(t_X,r)(t/r)^\beta\bigr)+O\bigl(M_X\pi_2(t_X,r')(t/r)^\beta\bigr),
\]
and \eqref{eq:quasi} gives (iii).
\end{proof}

\subsection{Comparison of letters}

\begin{proposition}
\label{prop:compare}
For \(t\ge t_*\) the limit
\[
 b(t)=\lim_{r\to\infty}\frac{\beta_{D_-^t}(r)}{\beta_{S'}(r)}
\]
exists. It is real, and \(|b(t)|\le CM_-(t)/\pi_2(1,t)\). There are \(\beta>0\) and \(K_1\), both absolute, such that the following holds. Let \(R_0\ge K_1t\), and let \(F\) be a word in \(j\) letters with disjoint boxes \(B(w_i,R_i)\) that contain their targets and do not meet \(B(w,2R_0)\). Then
\begin{itemize}
\item[(a)] for \(t\ge t_*\), \(\displaystyle\bigl|\langle D_-^t(w)\,F\rangle-b(t)\,\langle S'_w\,F\rangle\bigr|\le C_j\,(t/R_0)^\beta\,M_-(t)\,\pi_2(t,R_0)\prod_i\cost_i(R_i)\);
\item[(b)] for \(1\le|w-w'|_\infty\le t\), \(\displaystyle\bigl|\langle S'_w\,F\rangle-\langle S'_{w'}\,F\rangle\bigr|\le C_j\,(t/R_0)^\beta\,\pi_2(1,R_0)\prod_i\cost_i(R_i)\).
\end{itemize}
\end{proposition}

\begin{proof}
Let \(D=D_-^t\), \(M=M_-(t)\) and \(Q(r)=\beta_D(r)/\beta_{S'}(r)\), a real number. By Lemma~\ref{lem:strength}(i) and \eqref{eq:quasi}, \(|Q(r)|\le CM/\pi_2(1,t)\) for \(r\ge K_1t\). For \(r'\ge r\ge K_1t\) part (iii) for \(D\) and for \(S'\), with the same \(\varpi\), gives
\[
 |Q(r')-Q(r)|=\frac{|\beta_D(r')-Q(r)\beta_{S'}(r')|}{|\beta_{S'}(r')|}\le\frac{C\bigl(M\pi_2(t,r')+|Q(r)|\pi_2(1,r')\bigr)(t/r)^\beta}{\pi_2(1,r')}\le\frac{CM}{\pi_2(1,t)}\,(t/r)^\beta .
\]
So the limit exists, it satisfies the stated bound, and
\begin{equation}
 \label{eq:bmatch}
 |\beta_D(r)-b(t)\beta_{S'}(r)|\le CM\,\pi_2(t,r)\,(t/r)^\beta\qquad(r\ge K_1t).
\end{equation}

(a) Explore \(B(w,R_0)\) with the parameter \(t\), and the boxes of \(F\). Suppose that the exploration of \(B(w,R_0)\) stops at \(r\). By Lemma~\ref{lem:strength}(ii) for \(D_-^t(w)\) and \(S'_w\), \eqref{eq:bmatch} and the bound for \(b(t)\),
\[
 \bigl|\operatorname{resp}(D_-^t(w))-b(t)\operatorname{resp}(S'_w)\bigr|\le CM\,\pi_2(t,r)\,(t/r)^\beta .
\]
Multiply by \eqref{eq:stop} and sum over \(r=\lfloor2^{-k}R_0\rfloor\). We may take \(\beta<\varepsilon_0\). By \eqref{eq:four} and \eqref{eq:quasi} the sum is at most
\[
 CM\,\pi_2(t,R_0)\sum_r(r/R_0)^{\varepsilon_0}(t/r)^\beta\le CM\,\pi_2(t,R_0)\,(t/R_0)^\beta .
\]
If the exploration gives up, then four strands cross \(A(w;2K_1t,R_0)\). For \(D_-^t(w)\) this contributes at most \(CM\pi_4(t,R_0)\). For \(S'_w\) continue the exploration below the radius \(K_1t\) with the parameter \(1\). As in the proof of Lemma~\ref{lem:raw} the contribution is at most \(C\pi_4(t,R_0)\pi_2(1,t)\), and with the factor \(b(t)\) at most \(CM\pi_4(t,R_0)\). By \eqref{eq:four} this has the claimed form. The boxes of \(F\) are treated as in the proof of Lemma~\ref{lem:raw}. The conditional expectation is multilinear in the responses, so the bounds for the single boxes can be multiplied.

(b) Explore \(B(w,R_0)\) with the parameter \(t\), for both letters. If the exploration stops at \(r\), Lemma~\ref{lem:strength}(ii) with \(\beta_{S'_w}(r)=\beta_{S'_{w'}}(r)\) shows that the two responses differ by at most \(C\pi_2(1,r)(t/r)^\beta\). Sum over \(r\) as before. If it gives up, continue around \(w\) or \(w'\) in the box of radius \(t\) with the parameter \(1\). The contribution is at most \(C\pi_4(t,R_0)\pi_2(1,t)\le C(t/R_0)^{\varepsilon_0}\pi_2(1,R_0)\).
\end{proof}

\section{The pair limit}
\label{sec:pair}

We write \(a_j=\pi_j(1,R)\) for \(j=2,4\). In this section and the next one, \(D_\pm^{tR}\) is used at scales \(tR\) with fixed macroscopic \(t\). Limits are taken for \(R\to\infty\) at fixed \(t,\tau\) and fixed macroscopic positions, unless we say otherwise. \(\varepsilon>0\) is an arbitrarily small number, and \(\beta\) is the absolute exponent of Proposition~\ref{prop:compare}. We may assume \(\beta\le\frac12\).

\subsection{Smeared pairs}

Let \(\rho\) be the limit density at scale one, the average of the densities \(b\) centred at \(\frac12\ee^{\ii\pi k/6}\), \(0\le k<12\), and let \(\rho_z^t\) be its image under \(x\mapsto z+tx\). Let \(C_\rho\) be as in \eqref{eq:Vdef}. For \(x\in\R^2\) and \(t,\tau\ge0\) put
\[
 \mathcal K_{\tau,t}(x)=\exp\Bigl(-\tfrac32\iint\log|x+\tau y-ty'|\,\rho(y)\rho(y')\,\dd y\,\dd y'\Bigr).
\]
Then \(\mathcal K_{\tau,t}(x)=|x|^{-3/2}\bigl(1+O((t+\tau)/|x|)\bigr)\) if \(|x|\ge2(t+\tau)\). Let \(v,w\) be vertices with \(v-w=Rx+o(R)\), \(x\ne0\). By Lemma~\ref{lem:tests} and Proposition~\ref{prop:variance},
\begin{equation}
 \label{eq:gausspair}
 \langle D_+^{\tau R}(v)\,D_-^{tR}(w)\rangle\longrightarrow C_\rho^2\,(t\tau)^{3/4}\,\mathcal K_{\tau,t}(x)\qquad(R\to\infty),
\end{equation}
since \(-\frac12K(g,g)=\frac34\iint\log|z-z'|\,\pi^{-2}g(z)g(z')\,\dd z\,\dd z'\) for \(g=\pi(\rho_x^\tau-\rho_0^t)\). The convergence is uniform for \(t\) and \(x\) in compact sets, because the lemma allows moving tests.

Put \(P_\tau=\langle D_+^{\tau R}(v)\,S'_w\rangle\). This number depends on \(R,v,w\). It is real: the orientation sum for a loop is \(\cw(\alpha)\) if it does not carry the mark \(\kappa_\ell\xi_\ell\) of \(S'_w\), and with this mark it is \(2\ii\kappa_\ell\sin(\frac\pi3+\alpha)\), and \(S'_w\) has the factor \(-2\ii\eta\). Assume \(|x|\ge16(t+\tau)\). Proposition~\ref{prop:compare}(a) with \(R_0\) and the box radius of \(v\) equal to \(\frac18|x|R\) gives
\[
 \bigl|\langle D_+^{\tau R}(v)D_-^{tR}(w)\rangle-b(tR)P_\tau\bigr|\le C_{\tau,x}\,t^\beta\,M_-(tR)\,M_+(\tau R)\,\pi_2(tR,R)
 \le C_{\tau,x,\varepsilon}\,t^{\beta+\frac12+\frac14-\varepsilon}
\]
for \(t\) small and \(R\ge R_0(t,\tau)\), by \eqref{eq:half} and Proposition~\ref{prop:twoarm}. With \(\varepsilon=\frac\beta2\) and \eqref{eq:gausspair},
\begin{equation}
 \label{eq:bP}
 b(tR)\,P_\tau=C_\rho^2\,(t\tau)^{3/4}\,\mathcal K_{\tau,t}(x)+O_{\tau,x}\bigl(t^{\frac34+\frac\beta2}\bigr)+o(1).
\end{equation}
The error of the approximation is smaller than the Gaussian value by a power of \(t\). Here both exponents \(\frac12\) and \(\frac14\) are needed.

\subsection{The normalization}

Fix a small absolute \(\tau_0\), and let \(P_{\tau_0}^*\) be \(P_{\tau_0}\) for the reference positions \(w=0\) and \(v=w_R\). By \eqref{eq:bP} with \(x=e_1\), \(P^*_{\tau_0}\ne0\) for large \(R\). Let
\[
 \nu_R=\frac{|P^*_{\tau_0}|}{C_\rho\tau_0^{3/4}\mathcal K_{\tau_0,0}(e_1)}>0,\qquad\varsigma_R=\operatorname{sgn}P^*_{\tau_0}.
\]
Since \(\mathcal K_{\tau_0,t}(e_1)=\mathcal K_{\tau_0,0}(e_1)(1+O(t))\), \eqref{eq:bP} gives
\begin{equation}
 \label{eq:bnu}
 \varsigma_R\,\nu_R\,b(tR)=C_\rho\,t^{3/4}\bigl(1+O(t^{\beta/2})\bigr)+o(1).
\end{equation}
If we insert this in \eqref{eq:bP} for general \(\tau\) and \(x\), divide by \(t^{3/4}\), and let \(R\to\infty\) and then \(t\downarrow0\), we obtain
\begin{equation}
 \label{eq:Plimit}
 \varsigma_R\,\nu_R^{-1}\,P_\tau\longrightarrow C_\rho\,\tau^{3/4}\,\mathcal K_{\tau,0}(x)\qquad(|x|>16\tau).
\end{equation}

\emph{The sign.} The \(o(1)\) in \eqref{eq:bnu} is uniform for \(t\) in compact subsets of \((0,1]\). So there are \(t_1>0\) and \(R_1\) such that \(\varsigma_Rb(T)>0\) for \(R\ge R_1\) and \(\frac12t_1R\le T\le t_1R\). Hence \(b\) has constant sign on each interval \([\frac12T',T']\), \(T'\ge t_1R_1\), and therefore on a half line \([T_1,\infty)\). Let \(\varsigma\) be this sign. Then \(\varsigma_R=\varsigma\) for all large \(R\).

\emph{A bound without cancellation.} By Lemma~\ref{lem:raw}, \(|P^*_{\tau_0}|\le CM_+(\tau_0R)\,a_2\). So \eqref{eq:bnu} gives \(|b(tR)|\ge c\,t^{3/4}/(M_+(\tau_0R)\,a_2)\) for \(t\le t_0\) and \(R\ge R_0(t)\). With \eqref{eq:half} and Proposition~\ref{prop:twoarm},
\begin{equation}
 \label{eq:Mb}
 M_-(tR)\,\pi_2(tR,R)\le\frac{C\,t^{1/2}}{M_+(\tau_0R)}\,C_\varepsilon\,t^{1/4-\varepsilon}\le C_\varepsilon\,t^{-\varepsilon}\,|b(tR)|\,a_2 .
\end{equation}

\subsection{From one smeared charge to none}

\begin{proposition}
\label{prop:pair}
If \(v-w=Rx+o(R)\) with \(x\ne0\), then \(\nu_R^{-2}\,\Ez[U_+(v)U_-(w)]\to|x|^{-3/2}\). In particular \(\nu_R/n(R)\to1\).
\end{proposition}

\begin{proof}
\emph{Step 1.} We have \(\Ez[D_+^{\tau R}(v)U_-(w)]=P_\tau+\langle D_+^{\tau R}(v)\,\omega_w\rangle\). By Lemma~\ref{lem:raw} the last term is at most \(C_xM_+(\tau R)\,a_4\). By \eqref{eq:bnu} at a fixed small \(t\) and the bound for \(b\) in Proposition~\ref{prop:compare}, \(\nu_R^{-1}\le C_t|b(tR)|\le C'_tM_-(tR)/a_2\). So by \eqref{eq:half} and \eqref{eq:four}
\[
 \nu_R^{-1}\,|\langle D_+^{\tau R}(v)\,\omega_w\rangle|\le C_{t,\tau,x}\,a_4/a_2\longrightarrow0 .
\]
With \eqref{eq:Plimit}, \(\varsigma\nu_R^{-1}\Ez[D_+^{\tau R}(v)U_-(w)]\to C_\rho\tau^{3/4}\mathcal K_{\tau,0}(x)\). The limit is real, and complex conjugation of the arrow functions gives
\begin{equation}
 \label{eq:Domega}
 \varsigma\,\nu_R^{-1}\,\langle D_-^{\tau R}(v)\,\omega_w\rangle=\varsigma\,\nu_R^{-1}\,\Ez[D_-^{\tau R}(v)U_+(w)]\longrightarrow C_\rho\,\tau^{3/4}\,\mathcal K_{\tau,0}(x).
\end{equation}

\emph{Step 2.} Now replace \(D_-^{\tau R}(v)\) by \(S'_v\). We have \(\langle S'_v\,\omega_w\rangle=\Ez[U_-(v)U_+(w)]-\Ez[U_+(v)U_+(w)]=:g_R\), and \(g_R=\Ez[U_+(v)U_-(w)]\), because the pair correlation is real and \(\Ez[U_+(v)U_+(w)]=0\) by Theorem~\ref{thm:A}. By Proposition~\ref{prop:compare}(a) at \(v\) with \(F=\omega_w\), \eqref{eq:Mb} and Lemma~\ref{lem:pairsize},
\begin{align*}
 \bigl|\langle D_-^{\tau R}(v)\,\omega_w\rangle-b(\tau R)\,g_R\bigr|&\le C_x\,\tau^\beta M_-(\tau R)\,\pi_2(\tau R,R)\,a_4\\
 &\le C_{x,\varepsilon}\,\tau^{\beta-\varepsilon}\,|b(\tau R)|\,a_2a_4\le C'_{x,\varepsilon}\,\tau^{\beta-\varepsilon}\,|b(\tau R)|\,g_R .
\end{align*}
So \(\varsigma\nu_R^{-1}\langle D_-^{\tau R}(v)\omega_w\rangle=\varsigma\nu_Rb(\tau R)\cdot\nu_R^{-2}g_R\,(1+O_x(\tau^{\beta/2}))\). By \eqref{eq:Domega} and \eqref{eq:bnu}, letting \(R\to\infty\) and then \(\tau\downarrow0\), \(\nu_R^{-2}g_R\) converges to \(\lim_{\tau\downarrow0}\mathcal K_{\tau,0}(x)=|x|^{-3/2}\). For \(x=e_1\) this is \(n(R)^2/\nu_R^2\to1\).
\end{proof}

All vertices are treated at once, those with a horizontal and those with a vertical primal bond.

\begin{corollary}
\label{cor:nR}
\begin{itemize}
\item[(i)] If \(v-w=Rx+o(R)\) with \(x\ne0\), then \(n(R)^{-2}\,\Ez[U_+(v)U_-(w)]\to|x|^{-3/2}\), uniformly for \(x\) in compact subsets of \(\R^2\setminus\{0\}\).
\item[(ii)] \(n(R)=R^{-3/4+o(1)}\), and for each \(\varepsilon>0\) there is \(C_\varepsilon\) with \(n(r)\le C_\varepsilon(R/r)^{3/4+\varepsilon}n(R)\) for \(1\le r\le R\).
\item[(iii)] \(n(R)^2\asymp a_2a_4\).
\end{itemize}
\end{corollary}

\begin{proof}
(i) is Proposition~\ref{prop:pair}. For \(\lambda>0\) it gives \(n(\lambda R)^2/n(R)^2\to\lambda^{-3/2}\), uniformly for \(\lambda\) in compact subsets of \((0,\infty)\). So \(n\) is regularly varying with exponent \(-\frac34\). Iterating over a fixed ratio gives (ii). (iii) is Lemma~\ref{lem:pairsize}.
\end{proof}

\section{Products and averages}
\label{sec:products}

\subsection{A bound for all products}

\begin{lemma}
\label{lem:products}
Let \(v_1,\dots,v_k\) be vertices, not necessarily distinct, \(k\ge2\), \(R\ge1\), \(s_i=\pm1\), and \(d_i=\min(R,\min_{j\ne i}|v_i-v_j|)\). For every \(\varepsilon>0\)
\[
 \Bigl|\Ez\prod_{i=1}^kU_{s_i}(v_i)\Bigr|\le C_\varepsilon^k\,n(R)^k\prod_{i=1}^k\Bigl(\frac R{\max(d_i,1)}\Bigr)^{\frac34+\varepsilon}.
\]
If \(\sum_is_i\ne0\), \(v_i=Rz_i+o(R)\) and the \(z_i\) are distinct, then \(n(R)^{-k}\,\Ez\prod_iU_{s_i}(v_i)\to0\).
\end{lemma}

\begin{proof}
Call \(i\) \emph{near} if \(d_i<16\) and \emph{far} otherwise. For far \(i\) let \(R_i=\lfloor d_i/8\rfloor\). The boxes \(B(v_i,R_i)\) of the far points are disjoint and contain no near point. Let \(F_0\) be the product of the \(U_{s_i}(v_i)\) over the near points. This is a function of the arrows at the near vertices with \(|F_0|\le1\). At the far points write \(U_-=U_++S'\) and use Proposition~\ref{prop:identity}. The expectation becomes a sum of at most \(2^k\) words in the letters \(\omega\) and \(S'\) at the far points, multiplied by \(F_0\). By Lemma~\ref{lem:raw}, and since \(\pi_4\le\pi_2\),
\[
 \Bigl|\Ez\prod_iU_{s_i}(v_i)\Bigr|\le C^k\prod_{\substack{i\text{ far}\\s_i=+}}\pi_4(1,d_i)\prod_{\substack{i\text{ far}\\s_i=-}}\pi_2(1,d_i).
\]
The complex conjugate has the same modulus and all signs exchanged. So the bound also holds with the roles of \(\pi_2\) and \(\pi_4\) exchanged. The geometric mean of the two bounds and Corollary~\ref{cor:nR} give
\[
 \Bigl|\Ez\prod_iU_{s_i}(v_i)\Bigr|\le C^k\prod_{i\text{ far}}n(d_i)\le C_\varepsilon^k\prod_{i\text{ far}}n(R)\Bigl(\frac R{d_i}\Bigr)^{\frac34+\varepsilon} .
\]
For a near point \(1\le C_\varepsilon n(R)R^{\frac34+\varepsilon}\). This proves the first claim. In the second case let \(k_\pm\) be the numbers of the two signs. For large \(R\) all points are far, and the smaller one of the two bounds is at most \(C(a_2a_4)^{k/2}(a_4/a_2)^{|k_+-k_-|/2}\), with \(C\) depending on the \(z_i\) and \(k\). Divide by \(n(R)^k\asymp(a_2a_4)^{k/2}\) and use \eqref{eq:four}.
\end{proof}

\subsection{Averaged fields}

Let \(f\) be bounded with compact support in \(\R^2\), \(s=\pm1\), and
\[
 \mathsf U_s^R(f)=\varsigma\,n(R)^{-1}\int f(z)\,U_s(\lfloor Rz\rceil)\,\dd z,\qquad
 \Theta_s^{R,t}(f)=C_\rho^{-1}t^{-3/4}\int f(z)\,D_s^{tR}(\lfloor Rz\rceil)\,\dd z .
\]

\begin{lemma}[Moments]
\label{lem:moments}
Let \(|f|\le1\) with support in a disc of radius one. Then \(\Ez|\mathsf U_s^R(f)|^{2j}\le(Cj)^{2j}\) for all \(j\ge1\) and \(R\ge1\).
\end{lemma}

\begin{proof}
Write the moment as an integral over \(z_1,\dots,z_{2j}\) of a product of \(2j\) fields, and use Lemma~\ref{lem:products} with \(\varepsilon=\frac18\). Let \(v_i=\lfloor Rz_i\rceil\). Since \(R|z_i-z_l|\le|v_i-v_l|+2\le3\max(|v_i-v_l|,1)\), the integrand is at most \(C^{2j}\prod_i\min_{l\ne i}|z_i-z_l|^{-7/8}\), up to a constant for the cap of \(d_i\) at \(R\). For almost every configuration let \(l(i)\) be the index of the point nearest to \(z_i\). There are at most \((2j)^{2j}\) maps \(i\mapsto l(i)\). For a map of this kind the graph with edges \(\{i,l(i)\}\) is a forest in which each component contains exactly one pair with \(l(l(i))=i\). A leaf of the forest gives an integral \(\int|z|^{-7/8}\dd z\) over a disc of radius two. When all leaves outside the pairs are removed, one after the other, there remain the pairs with \(l(l(i))=i\), and each gives \(\iint|z-z'|^{-7/4}\,\dd z\,\dd z'\). Both integrals are finite.
\end{proof}

\begin{lemma}
\label{lem:L2}
\(\displaystyle\lim_{t\downarrow0}\limsup_{R\to\infty}\Ez\bigl|\mathsf U_s^R(f)-\Theta_s^{R,t}(f)\bigr|^2=0\).
\end{lemma}

\begin{proof}
By complex conjugation we may take \(s=-1\). Expand the square and consider the four terms. Put \(I(f)=\iint f(z)\overline{f(z')}\,|z-z'|^{-3/2}\,\dd z\,\dd z'\).

\emph{The term \(\Ez|\mathsf U^R_-(f)|^2\)} is the integral of \(f(z)\overline{f(z')}\,n(R)^{-2}\,\Ez[U_-(\lfloor Rz\rceil)U_+(\lfloor Rz'\rceil)]\). By Corollary~\ref{cor:nR}(i) the integrand converges for \(z\ne z'\), and by Lemma~\ref{lem:products} it is at most \(C_\varepsilon|z-z'|^{-3/2-2\varepsilon}\). So the term tends to \(I(f)\).

\emph{The term \(\Ez|\Theta^{R,t}_-(f)|^2\).} At fixed \(t\) the integrand is bounded, and by Lemma~\ref{lem:tests} the term tends to \(\iint f(z)\overline{f(z')}\,\mathcal K_{t,t}(z-z')\,\dd z\,\dd z'\) as \(R\to\infty\). Since \(\rho\) is bounded, \(\mathcal K_{t,t}(x)\le C(|x|+t)^{-3/2}\) for all \(x\). As \(t\downarrow0\) the integral tends to \(I(f)\).

\emph{The mixed terms.} It is enough to consider the integral of \(f(z)\overline{f(z')}\,k_R(z,z')\) with
\[
 k_R(z,z')=\varsigma\,n(R)^{-1}C_\rho^{-1}t^{-3/4}\,\Ez\bigl[U_-(\lfloor Rz\rceil)\,D_+^{tR}(\lfloor Rz'\rceil)\bigr].
\]
By Step 1 in the proof of Proposition~\ref{prop:pair}, \(k_R(z,z')\to\mathcal K_{t,0}(z'-z)\) for \(|z-z'|\ge17t\), uniformly on compact sets, and \(\mathcal K_{t,0}(x)\le C|x|^{-3/2}\) there. Cut the plane into squares \(\Sigma\) of side \(t\), and let \(\mathcal N_t\) be the set of ordered pairs \((\Sigma,\Sigma')\) of squares that meet the support of \(f\) and have distance at most \(17t\). There are at most \(C_ft^{-2}\) such pairs. For one pair the Cauchy--Schwarz inequality gives
\[
 \Bigl|\iint_{\Sigma\times\Sigma'}f(z)\overline{f(z')}\,k_R(z,z')\,\dd z\,\dd z'\Bigr|\le\bigl(\Ez|\mathsf U^R_-(f\one_\Sigma)|^2\bigr)^{1/2}\bigl(\Ez|\Theta^{R,t}_-(f\one_{\Sigma'})|^2\bigr)^{1/2}.
\]
By the bounds for the first two terms, for large \(R\) the first expectation is at most \(C_{f,\varepsilon}\,t^{4-\frac32-2\varepsilon}\) and the second at most \(C_f\,t^{4-\frac32}\). So all pairs in \(\mathcal N_t\) together contribute at most \(C_{f,\varepsilon}\,t^{\frac12-\varepsilon}\). For the other pairs of squares \(|z-z'|\ge17t\), and their contribution tends to the integral of \(f(z)\overline{f(z')}\,\mathcal K_{t,0}(z'-z)\) over these pairs as \(R\to\infty\). As \(t\downarrow0\) this tends to \(I(f)\), by dominated convergence.

So the four terms cancel in the limit \(R\to\infty\), then \(t\downarrow0\).
\end{proof}

\subsection{The continuum fields}

A field with \eqref{eq:compact} can be constructed as follows. Let \(H_0\) be the centered Gaussian field with covariance \(K\) on functions with integral zero, \(\rho_*\) a smooth compactly supported probability density, and \(\chi\) an independent variable that is uniform on the unit circle. For \(\int g=\pi m\), \(m\in\Z\), put \(\ee^{\ii H(g)}=\chi^m\,\ee^{\ii H_0(g-\pi m\rho_*)}\). This is multiplicative in \(g\) and satisfies \eqref{eq:compact}, and \eqref{eq:compact} determines all joint laws of these variables and of the \(H(g)\) with \(\int g=0\).

Let \(\varrho,\varrho'\) be two bounded, compactly supported probability densities, and let \(\Theta_s^{t}(f)[\varrho]=C_\varrho^{-1}t^{-3/4}\int f(z)\,\ee^{\ii s\pi H(\varrho_z^t)}\,\dd z\). By \eqref{eq:compact},
\[
 \mathbf E\bigl[\Theta_s^t(f)[\varrho]\,\overline{\Theta_s^{t'}(f')[\varrho']}\bigr]
 =\iint f(z)\overline{f'(z')}\exp\Bigl(-\tfrac32\iint\log|z-z'+ty-t'y'|\,\varrho(y)\varrho'(y')\,\dd y\,\dd y'\Bigr)\dd z\,\dd z' .
\]
The exponential is at most \(C(|z-z'|+t+t')^{-3/2}\) and tends to \(|z-z'|^{-3/2}\) as \(t,t'\downarrow0\). So the right side tends to \(\iint f\overline{f'}|z-z'|^{-3/2}\), for all choices of \(\varrho,\varrho'\). Hence \(\Theta_s^t(f)[\varrho]\) converges in \(L^2\) as \(t\downarrow0\), and the limit \(V_s(f)\) does not depend on \(\varrho\). This proves the statements after \eqref{eq:Vdef}.

\begin{proof}[Proof of Theorem~\ref{thm:B}(iii)]
Fix \(t>0\). For bounded \(f_i\) and real smooth \(g_j\) with \(\int g_j=0\) we claim that
\begin{equation}
 \label{eq:jointTheta}
 \bigl(\Theta^{R,t}_{s_i}(f_i)\bigr)_i,\ \bigl(h_R(g_j)\bigr)_j\ \longrightarrow\ \bigl(\Theta^t_{s_i}(f_i)[\rho]\bigr)_i,\ \bigl(H(g_j)\bigr)_j\qquad(R\to\infty)
\end{equation}
in law. The variables \(\Theta^{R,t}\) are bounded, and the \(h_R(g_j)\) are tight. So it is enough that the expectation of every product of variables \(\Theta^{R,t}_{s_i}(f_i)\), their complex conjugates and a character \(\exp(\ii\sum_j\lambda_jh_R(g_j))\) converges. This expectation is an integral over the points \(z\) of bounded expectations \(\Ez\,\ee^{\ii h_R(g_R)}\), where \(g_R\) converges uniformly to a combination of the \(\pm\pi\rho_z^t\) and \(\sum_j\lambda_jg_j\). By Lemma~\ref{lem:tests}(ii) and \eqref{eq:compact} it converges to the corresponding expectation for \(H\).

Let \(R\to\infty\) and then \(t\downarrow0\). By \eqref{eq:jointTheta}, Lemma~\ref{lem:L2} and the \(L^2\) convergence of \(\Theta^t_s(f)[\rho]\) to \(V_s(f)\), the vector of the \(\mathsf U^R_{s_i}(f_i)\) and \(h_R(g_j)\) converges in law to the vector of the \(V_{s_i}(f_i)\) and \(H(g_j)\), since the expectation of every bounded Lipschitz function converges. The limit law is invariant under \(\chi\mapsto-\chi\), that is, under a common change of sign of all \(V_{s_i}(f_i)\), because \(\int g_j=0\). So the factor \(\varsigma\) in \(\mathsf U^R_{s_i}(f_i)\) can be dropped, which gives the vector in the theorem. All moments of the \(\mathsf U_s^R(f)\) are bounded: write \(f\) as a finite sum of bounded functions with supports in discs of radius one, and use Lemma~\ref{lem:moments}. The variables \(h_R(g_j)\) have bounded exponential moments by the next lemma. So all joint moments converge.
\end{proof}

\begin{lemma}
\label{lem:expmoments}
Let \(g\) be real, bounded and compactly supported with \(\int g=0\). For every \(\lambda\in\R\) the expectations \(\Ez\,\ee^{\lambda h_R(g)}\), \(R\ge1\), are bounded.
\end{lemma}

\begin{proof}
Let \(a_\ell=g_R(\Int\ell)\). By \eqref{eq:identity}, \(\Ez\,\ee^{\lambda h_R(g)}=\E\prod_\ell(\cosh\lambda a_\ell+\ii\sqrt3\sinh\lambda a_\ell)\). The modulus of a factor is \((1+4\sinh^2\lambda a_\ell)^{1/2}\le\exp(C_{\lambda,g}a_\ell^2)\). As in the proof of Lemma~\ref{lem:tests}(i), the loops \(\ell\) with \(a_\ell\ne0\) and diameter between \(2^{-i}R\) and \(2^{1-i}R\), \(i\ge1\), have \(a_\ell^2\le C_g4^{-2i}\), and their number is at most a sum \(\sum_{y\in Y_i}\Nst(y,\sigma_i)\) with \(|Y_i|\le C_g4^i\), as long as \(2^{-i}R\ge20\). The number of the loops with diameter at least \(R\) is bounded by a sum of the same kind with \(|Y_0|\le C_g\) and \(a_\ell^2\le C_g\). The loops of diameter at most \(40\) contribute at most \(C_gR^2\cdot R^{-4}\) to \(\sum_\ell a_\ell^2\). So \(\sum_\ell a_\ell^2\le C_g+C_g\sum_{i\ge0}4^{-2i}\sum_{y\in Y_i}\Nst(y,\sigma_i)\). By Hölder's inequality with the exponents \(2^{i+1}\), and again for the at most \(C_g4^i\) terms at each \(i\), \(\E\exp(C\sum_\ell a_\ell^2)\) is at most
\[
 \ee^{C'}\prod_{i\ge0}\sup_{y}\Bigl(\E\exp\bigl(C'2^{i+1}4^{-2i}4^i\,\Nst(y,\sigma_i)\bigr)\Bigr)^{2^{-i-1}},
\]
and this is finite by Lemma~\ref{lem:strands}, uniformly in \(R\).
\end{proof}

\subsection{Sharp points}

\begin{proof}[Proof of Theorem~\ref{thm:B}(i),(ii)]
(i) is in Corollary~\ref{cor:nR}. For \(k=1\) the expectation in (ii) is \(\E\omega_{v_1}=0\) or its complex conjugate. If \(k\ge2\) and \(\sum_is_i\ne0\), (ii) is in Lemma~\ref{lem:products}. Let \(\sum_is_i=0\), and let \(4d_0\) be the smallest distance between the points \(z_i\), or \(4d_0=1\) if this is smaller. Let \(b_\delta\) be a smooth probability density with support in the disc of radius \(\delta\) around \(0\), \(\delta\) small. We compare \(\Ez\prod_iU_{s_i}(v_i)\) with the average
\[
 \int\Ez\prod_iU_{s_i}(\lfloor R(z_i+y_i)\rceil)\,\prod_ib_\delta(y_i)\,\dd y_i .
\]
Replace the points one after the other. In one step the vertex \(v_i\) is replaced by a vertex \(v_i'\) with \(|v_i-v_i'|_\infty\le2\delta R\), and the other vertices \(u_l\) are fixed, with \(|u_l-Rz_l|\le2\delta R\). We may assume \(s_i=-1\), since otherwise we take the complex conjugate of the whole product. Write \(U_-=U_++S'\) at \(v_i\) and \(v_i'\) and at all other points with \(s_l=-1\), and expand. In the terms with \(S'_{v_i}\) and \(S'_{v_i'}\) use Proposition~\ref{prop:compare}(b) with \(t=2\delta R\) and \(R_0\) and all \(R_l\) equal to \(\frac14d_0R\). The number of signs \(+\) is \(k/2\). So these terms differ by at most
\[
 C\,\delta^\beta\,\pi_2(1,R)^{k/2}\,\pi_4(1,R)^{k/2}\le C\,\delta^\beta\,n(R)^k,
\]
with \(C\) depending on \(k\) and \(d_0\). In the terms with \(\omega_{v_i}\) or \(\omega_{v_i'}\) one factor \(\pi_2(1,R)\) is replaced by \(\pi_4(1,R)\). By Lemma~\ref{lem:raw} and \eqref{eq:four} they are \(o(n(R)^k)\). So the change in all steps together is at most \((C\delta^\beta+o(1))\,n(R)^k\).

Divided by \(n(R)^k\), the average is \(\varsigma^{-k}\,\Ez\prod_i\mathsf U_{s_i}^R(b_\delta(\,\cdot-z_i))\), and \(\varsigma^k=1\) since \(k\) is even. By Theorem~\ref{thm:B}(iii) it converges to \(\mathbf E\prod_iV_{s_i}(b_\delta(\,\cdot-z_i))\) as \(R\to\infty\). It remains to compute this expectation. By Lemma~\ref{lem:continuum} below with \(f_i=b_\delta(\,\cdot-z_i)\) it is
\[
 \int\prod_{i<l}|z_i-z_l+y_i-y_l|^{\frac32s_is_l}\prod_ib_\delta(y_i)\,\dd y_i,
\]
and this tends to \(\prod_{i<l}|z_i-z_l|^{\frac32s_is_l}\) as \(\delta\downarrow0\).
\end{proof}

\begin{lemma}
\label{lem:continuum}
Let \(\sum_is_i=0\), and let \(f_1,\dots,f_k\) be bounded functions with disjoint compact supports. Then
\[
 \mathbf E\prod_{i=1}^kV_{s_i}(f_i)=\int\prod_if_i(x_i)\prod_{i<l}|x_i-x_l|^{\frac32s_is_l}\prod_i\dd x_i .
\]
\end{lemma}

\begin{proof}
Since \(V_s\) does not depend on the density, take \(\varrho\) to be the uniform density on the unit disc. Let \(I_\varrho=\iint\log|y-y'|\varrho(y)\varrho(y')\,\dd y\,\dd y'\) and \(L_t(x)=\iint\log|x+t(y-y')|\,\varrho(y)\varrho(y')\,\dd y\,\dd y'\). By the mean value property of the logarithm, \(L_t(x)=\log|x|\) for \(|x|\ge2t\). By \eqref{eq:compact}
\[
 \mathbf E\prod_i\Theta^t_{s_i}(f_i)[\varrho]=\int\prod_if_i(x_i)\exp\Bigl(\tfrac32\sum_{i<l}s_is_lL_t(x_i-x_l)\Bigr)\prod_i\dd x_i,
\]
which for small \(t\) is the right side of the claim. Since \(\Theta_s^t(f)[\varrho]\to V_s(f)\) in \(L^2\), it is enough that \(\mathbf E|\Theta_s^t(f)[\varrho]|^{2j}\) is bounded for \(0<t\le1\), for each \(j\) and each bounded \(f\) with compact support. This moment is at most \(\sup|f|^{2j}\) times the integral over \(x_1,\dots,x_{2j}\) in the support of \(f\) of \(\exp(\frac32\sum_{i<l}s_is_lL_t(x_i-x_l))\), with \(j\) signs of each kind. Let \(d_i\) be the distance from \(x_i\) to the nearest other point and \(r_i=\max(t,\frac14d_i)\). Let \(\mu_i\) be the uniform probability measure on the disc \(\mathsf D(x_i,r_i)\), and \(\mu=\sum_is_i\mu_i\). If \(r_i=r_l=t\), then \(\iint\log|z-z'|\,\mu_i(\dd z)\mu_l(\dd z')=L_t(x_i-x_l)\). If \(r_i>t\) or \(r_l>t\), then \(r_i,r_l\le\frac14|x_i-x_l|\), the discs are disjoint, and both sides are equal to \(\log|x_i-x_l|\). So
\[
 \sum_{i\ne l}s_is_lL_t(x_i-x_l)=\iint\log|z-z'|\,\mu(\dd z)\mu(\dd z')-\sum_i(\log r_i+I_\varrho)\le-\sum_i(\log r_i+I_\varrho),
\]
because \(\mu\) has total mass zero, and \(-\log|z-z'|\) is positive definite on such measures of finite energy. Hence the integrand is at most \(C^{2j}\prod_ir_i^{-3/4}\le C'^{2j}\prod_id_i^{-3/4}\), and its integral is finite by the argument in the proof of Lemma~\ref{lem:moments}.
\end{proof}

\section{Remarks}

\paragraph{Arm exponents.} By Corollary~\ref{cor:nR}, \(\pi_2(1,R)\,\pi_4(1,R)=R^{-3/2+o(1)}\). This agrees with the exponents \(\frac14\) and \(\frac54\) for two and four arms in Theorem~\ref{thm:onearm}. Their sum \(\frac32\) is twice the dimension of \(U_\pm\).

\paragraph{The role of the one-arm exponent.} Theorem~\ref{thm:onearm} is used only for \(\sigma^2\le3/\pi\). If the value \(\sigma^2=3/\pi\) is taken from \cite{OA-GFF}, then Theorems~\ref{thm:GFF} and~\ref{thm:SLE} are the only recent results that the proof of Theorem~\ref{thm:B} needs. In that case Proposition~\ref{prop:exponents}(ii) shows that the probability of an open path from \(0\) to distance \(R\) is at most \(R^{-5/48+o(1)}\).

\paragraph{Use of AI.}
Anthropic's Claude developed the proofs, searched the literature and prepared the manuscript under the author's direction. A separate Claude run refereed the complete paper without reading the work that led to it and checked the revised passages. Theorem~\ref{thm:A} and Proposition~\ref{prop:identity} were tested by exact enumeration on small boxes and on a small torus. These checks are not a substitute for review by a human referee.

\end{document}